\pdftrailerid{}
\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage[letterpaper,top=1.05in,bottom=1.04in,left=1.10in,right=1.10in,
 headheight=15pt,headsep=18pt,footskip=30pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{newpxtext,newpxmath}
\expandafter\def\csname SourceSansPro@scale\endcsname{.93}

\usepackage{microtype,fancyhdr,xcolor}
\usepackage[hypertexnames=false,bookmarksnumbered]{hyperref}
\usepackage{bookmark}
\definecolor{ink}{HTML}{172F43}
\definecolor{teal}{HTML}{00645E}
\hypersetup{colorlinks=true,linkcolor=teal,citecolor=teal,urlcolor=teal,
 pdftitle={Stationary vacuum ends and their multipole moments},
 pdfauthor={},pdfcreator={},pdfproducer={}}
\allowdisplaybreaks[2]
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{remark}

\numberwithin{equation}{section}
\newcommand{\R}{\mathbb R}

\newcommand{\dd}{\mathrm d}
\newcommand{\sph}{\mathbb S^2}
\newcommand{\TF}{\mathrm{TF}}
\newcommand{\pg}{\mathbf g}
\newcommand{\D}{\mathcal D}
\newcommand{\K}{\mathcal K}
\newcommand{\LL}{\mathcal L}
\newcommand{\HH}{\mathcal H}
\newcommand{\RR}{\mathcal R}
\newcommand{\half}{\tfrac12}
\newcommand{\rd}{\partial}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\Ric}{Ric}
\DeclareMathOperator{\Scal}{Scal}
\DeclareMathOperator{\STF}{STF}
\DeclareMathOperator{\Rm}{Rm}
\DeclareMathOperator{\dist}{dist}
\newcommand{\paper}[2]{\href{https://doi.org/#1}{#2}}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}

\begin{document}
\thispagestyle{empty}
\begin{center}
{\small\sffamily\bfseries\color{teal}PREPRINT \quad / \quad DECEMBER 2026\par}
\vspace{15pt}
{\LARGE\bfseries\color{ink}Stationary vacuum ends \\[4pt] and their multipole moments\par}
\end{center}
\vspace{14pt}

\begin{abstract}
We establish three distinct results on four-dimensional strictly stationary vacuum ends. First, for ends admitting an analytic conformal completion at spatial infinity, two lists of real symmetric trace-free tensors occur as the Geroch--Hansen mass and current multipole moments precisely when the current monopole vanishes and the tensors satisfy a factorial growth bound. No symmetry is assumed and the mass monopole may vanish or take either sign; at zero mass, nonparallel mass and current dipoles occur without static counterparts. After a canonical origin-centering condition valid across zero mass, the moment lists modulo proper rotations classify the spacetime germs under oriented, time-oriented isometries without specifying the stationary Killing field in advance. Second, any smooth stationary vacuum end admitting an asymptotically flat radial chart extends to a real-analytic conformal completion across zero mass, without dividing the conformal factor by the mass monopole. Third, completeness of spatial distances measured in the local rest spaces of stationary observers implies completeness of the conformally rescaled orbit metric on any end, and on a spherical exterior implies asymptotic flatness and the required radial chart via a self-contained proof of cubic volume growth and Euclidean rescaled annuli. In conformal geodesic coordinates at infinity, one system of factored radial equations serves both to remove the point and to construct the end with prescribed moments; a binomial weight on powers of the squared radius gives the harmonic-preserving flat Laplace inverse norm $3/4$ across two derivatives.
\end{abstract}

\section{The data at infinity}\label{sec:data}

Which lists of mass and current multipole moments can occur outside an isolated stationary system in vacuum? We ask here for the vacuum exterior near spatial infinity; continuing a given exterior inward to a regular material boundary is a separate problem. To keep local analysis at spatial infinity distinct from global Riemannian geometry on complete ends, we formulate the classification as three independent theorems whose hypotheses meet cleanly.

Fix the time and space orientations and use units $G=c=1$ with metric signature $(-,+,+,+)$. On the product of the time axis $\R$ with the closed exterior $\mathcal M$ of an open ball in $\R^3$ (or, in Theorem~\ref{thm:completeness}(a), any connected three-manifold $\mathcal M$ with compact smooth boundary), consider a smooth strictly stationary vacuum spacetime
\begin{equation}
 \pg=-u^2(\dd t+\alpha)^2+q,\qquad V=u^2,\qquad \gamma=Vq,
 \label{eq:unnorm}
\end{equation}
with $u>0$, $q$ Riemannian on $\mathcal M$ and all coefficients independent of $t$. The metric $q$ measures spatial lengths projected orthogonally to the future timelike Killing field $K=\rd_t$ into the local rest spaces of the stationary observers; it requires no global spacelike hypersurface synchronizing their clocks. We compare germs on full product tails obtained by discarding a bounded subset of $\mathcal M$. A spacetime isometry of germs is represented by an orientation- and time-orientation-preserving diffeomorphism between such tails identifying the chosen spatial infinities; it need not preserve the time section $t=0$.

On a simply connected exterior $\mathcal M$, the vacuum equations supply a twist potential $\omega$ satisfying $\dd\omega=-V^2 *_\gamma\dd\alpha$; we say the end is \emph{normalized} when $V\to1$ and $\omega\to0$ at infinity, so that
\begin{equation}
 \pg=-V(\dd t+\alpha)^2+V^{-1}\gamma,\qquad
 \dd\omega=-V^2 *_\gamma\dd\alpha,\qquad
 V\longrightarrow1,\quad \omega\longrightarrow0 .
 \label{eq:spacetime}
\end{equation}
Fix the orientation for $*_\gamma$ by right-handed physical Cartesian axes $y$. Under inversion $x=y/|y|^2$, give the compact tangent space at infinity the orientation of the $x$ axes, opposite to the physical orientation transported by inversion. Define the Hansen potentials
\begin{equation}
 Z=(Z_M,Z_J)=\left(\frac{1-V^2-\omega^2}{4V},\frac{\omega}{2V}\right),
 \qquad \chi=\sqrt{\tfrac14+Z\cdot Z}=\frac{1+V^2+\omega^2}{4V},
 \label{eq:potentials}
\end{equation}
where the dot is the Euclidean pairing on $\R^2$. Our mass potential $Z_M$ has sign opposite to Hansen~\cite[(1.1), (3.14)]{hansen} and Ace\~na~\cite[p.~276]{acena} so that positive Schwarzschild mass gives a positive monopole $M_0=m$; our twist sign follows~\cite[pp.~275--276]{acena}. Reflecting $Z_M$ negates every mass moment while leaving every current moment unchanged.

An \emph{analytic conformal completion} of \eqref{eq:spacetime} adjoins a point $i$ such that punctured neighborhoods of $i$ and orbit tails are cofinal, and the fields $h=\Omega^2\gamma$, $\Omega$ and $\phi=\Omega^{-1/2}Z$ extend real-analytically across $i$ with $h(i)$ positive definite and
\begin{equation}
 \Omega>0\ \text{off }i,\qquad
 \Omega(i)=0,\qquad \dd\Omega(i)=0,\qquad D_h^2\Omega(i)=2h(i).
 \label{eq:completion}
\end{equation}
Let $E_0$ be an oriented Euclidean three-space, with covariant tensor norm given by the Hilbert--Schmidt norm in an orthonormal frame. A \emph{marking} at $i$ consists of an oriented orthonormal frame identifying $T_i$ with $E_0$ together with an \emph{origin}, defined as the equivalence class of $\Omega$ under $\Omega\mapsto e^\kappa\Omega$ with $\kappa(i)=0$ and $\dd\kappa(i)=0$. Write $\D_h=\STF D_h$ for the symmetric trace-free covariant derivative and $S_h=\Ric_h^{\TF}$ for the trace-free Ricci tensor, and let products of symmetric trace-free tensors denote the symmetric trace-free projection of their tensor product. Define two sequences of symmetric trace-free tensors recursively on each component $A\in\{M,J\}$ of $\phi$ by
\begin{equation}
 P_0=\phi_A,\qquad P_1=\D_h P_0,\qquad
 P_{n+1}=\D_h P_n-a_n S_h P_{n-1},\quad
 a_n=n(n-\tfrac12),\quad n\ge1 .
 \label{eq:recursion}
\end{equation}
Evaluating at $i$ in the chosen frame yields the Geroch--Hansen mass and current multipole moments $M_n$ and $J_n$ of rank $n$, with no factorial divided out~\cite[(2.7)]{hansen}. By Lemmas~\ref{lem:conformal} and~\ref{lem:comparison}, $(M_n,J_n)$ depend only on the marking. A marked isometry preserves the normalized Killing field $K$ and, under extension to $i$, the origin and frame.

\begin{theorem}[Prescribed multipoles and classification of analytic ends]\label{thm:moments}
For normalized stationary vacuum ends~\eqref{eq:spacetime} admitting an analytic conformal completion~\eqref{eq:completion}, the moment map from marked spacetime germs to pairs of sequences $(M_n,J_n)_{n\ge0}$ of real symmetric trace-free tensors on $E_0$ is a bijection onto all pairs satisfying $J_0=0$ and, for some constants $C,L>0$,
\begin{equation}
 |M_n|+|J_n|\le C L^n n!\qquad(n\ge0).
 \label{eq:bound}
\end{equation}
In a suitable time section, every constructed end has asymptotic falloff~\eqref{eq:falloff}, complete rest-space metric $q$ toward infinity, signed ADM energy $m=M_0\in\R$ of unrestricted sign, and zero ADM linear momentum.

Whether the moment list vanishes and, for nonzero lists, the least occupied rank $\ell\ge0$ are independent of the origin. For every nonzero list there is a unique centered origin satisfying
\begin{equation}
 M_\ell^I M_{\ell+1,Ia}+J_\ell^I J_{\ell+1,Ia}=0 ,
 \label{eq:orthogonal}
\end{equation}
where $I$ contracts $\ell$ indices. Centered lists satisfying~\eqref{eq:bound} with $J_0=0$, taken modulo simultaneous proper rotations in $SO(3)$, classify all such spacetime germs under oriented, time-oriented isometries without specifying the stationary Killing field in advance. The zero list corresponds to the flat Minkowski germ.
\end{theorem}

When $m=M_0\ne0$, $\ell=0$ and centering~\eqref{eq:orthogonal} reduces to $M_1=0$. At $m=0$, a nonparallel pair of dipoles $(M_1,J_1)$ with all other ranks zero already occurs; it has no axis of symmetry and cannot arise by rotating the two potentials of a static solution. The proof uses no continuation in the mass parameter.

To pass from smooth asymptotically flat ends to Theorem~\ref{thm:moments} without assuming analyticity at infinity or $M_0\ne0$, write $O_k(R^{-p})$ for bounds through $k$ Cartesian derivatives gaining one inverse power per derivative, and similarly for $o_k$ and for powers of $r=|x|$ near zero.

\begin{theorem}[Analytic conformal completion across zero mass]\label{thm:completion}
Suppose a smooth normalized stationary vacuum end~\eqref{eq:spacetime} carries an exterior chart $y=Rn$, $n\in\sph$, in which
\begin{equation}
 \gamma n=n,\qquad \gamma-I=O_5(R^{-3/2}),\qquad Z=O_5(R^{-1}),
 \label{eq:entry}
\end{equation}
where $\gamma n$ denotes matrix multiplication. In the inverted chart $x=y/R^2$, $r=|x|$, the fields $h=r^4\gamma$, $\Omega=r^2$ and $\phi=Z/r$ extend real-analytically across $x=0$ to an analytic conformal completion satisfying~\eqref{eq:completion}, without restriction on $M_0\in\R$. The same conclusion holds after straightening outgoing rays if $\gamma-I=O_7(R^{-3/2})$ and $Z=O_7(R^{-1})$ in a Cartesian chart. Moreover, any orbit isometry between smooth completions with $C^2$ defining factors satisfying~\eqref{eq:completion} extends smoothly and conformally across the added points with multiplier one.
\end{theorem}

Classical analyticity proofs at spatial infinity for stationary vacuum ends~\cite{beig-1981,kundu-1981} divide the conformal factor by $M_0^2\ne0$ (compare~\eqref{eq:canonical} in Appendix~\ref{app:null}). Using squared $h$-geodesic distance $\Omega=r^2$ in radial gauge avoids division by the monopole and handles $M_0=0$ on the same footing.

Finally, we drop all asymptotic decay and lapse bounds and assume only physical spatial completeness in the local rest spaces of the stationary observers. A Riemannian metric on $\mathcal M$ is \emph{complete toward infinity} if every curve escaping all compact subsets of $\mathcal M$ has infinite length.

\begin{theorem}[Physical completeness and entry from a complete end]\label{thm:completeness}
Let~\eqref{eq:unnorm} be a smooth strictly stationary vacuum spacetime on $\R\times\mathcal M$.
\begin{enumerate}
\item[\textup{(a)}] On any connected three-manifold $\mathcal M$ with compact smooth boundary, completeness of the rest-space metric $q$ toward infinity, completeness of the conformal orbit metric $\gamma$ toward infinity, completeness of all affine spacetime geodesics up to $\rd\mathcal M$, and completeness of $u^{-2p}\gamma$ toward infinity for any fixed $|p|<2$ are equivalent. The exponent range $|p|<2$ is sharp.
\item[\textup{(b)}] When $\mathcal M$ is the closed exterior of an open ball in $\R^3$ and $\gamma$ is complete toward infinity, a unique positive constant rescaling $t\mapsto a^{-1}t$ of $K$ gives $u\to1$. After subtracting the limiting twist constant so $\omega\to0$, the end admits an exterior radial chart satisfying~\eqref{eq:entry} at every derivative order.
\end{enumerate}
\end{theorem}

\begin{corollary}\label{cor:full}
On the product of $\R$ with the closed exterior of a ball in $\R^3$, smooth strictly stationary vacuum germs whose rest-space metric $q$ is complete toward infinity are classified up to oriented, time-oriented spacetime isometry by centered moment lists satisfying $J_0=0$, \eqref{eq:bound} and~\eqref{eq:orthogonal} modulo $SO(3)$ (with the zero list corresponding to the flat Minkowski germ).
\end{corollary}

\paragraph{Prior work and logical independence of the proofs.}
Geroch~\cite[p.~2586]{geroch} posed the multipole prescription and uniqueness conjectures for static fields. Simon and Beig~\cite[Theorem~2]{sb} constructed formal stationary expansions to arbitrary finite order. B\"ackdahl and Herberthson~\cite[Theorem~8 and p.~6006]{bh} reduced the recursion along complex null geodesics, proved necessity of a convergent harmonic generating series, and asked whether it suffices for real monopole, including zero mass. Sufficiency was proved in the axisymmetric stationary case by B\"ackdahl~\cite[Theorem~8]{backdahl} and in the static case by Herberthson~\cite[Theorem~1 and \S4]{herberthson}, who proposed the general stationary extension at nonzero real mass. Ace\~na~\cite[Theorem~1.1, Corollary~3.4 and \S9]{acena} proved convergence for Friedrich cylinder data defined from trace-free jets of the spin potential and conformal Ricci tensor at $M_0\ne0$, leaving open the convergence of the inverse map from Geroch--Hansen moments; Appendix~\ref{app:null} supplies a quantitative analytic bijection between the two data sets at $M_0>0$. Whether rest-space completeness implies asymptotic flatness without a prior lower bound on the lapse $u$ was posed by Reiris~\cite[\S1.1]{one}; a related use of escaping conformal minimizers and a logarithmic index estimate appears in Zhang~\cite[Lemmas~3.1 and~4.1]{zhang}.

The sections are arranged so that each theorem is independent of the later geometric inputs:
\begin{itemize}
\item \emph{Theorem~\ref{thm:moments}} is proved completely in Sections~\ref{sec:orbit}--\ref{sec:lift}. Section~\ref{sec:quotient} introduces the quotient-binomial spaces on power series and places any given analytic completion directly into radial geodesic gauge by a local eikonal contraction at $i$, without using Theorems~\ref{thm:completion} or~\ref{thm:completeness}.
\item \emph{Theorem~\ref{thm:completion}} is proved in Sections~\ref{sec:regular}--\ref{sec:analytic} (together with Lemma~\ref{lem:comparison} in Section~\ref{sec:lift}), using the radial equations of Section~\ref{sec:rays} and the abstract factored metric lemma of Section~\ref{sec:prescription}, with no appeal to Section~\ref{sec:entry} or Appendix~\ref{app:cubic}.
\item \emph{Theorem~\ref{thm:completeness}(a)} is proved in Section~\ref{sec:entryequiv} from the orbit Ricci identity and harmonic-map Bochner inequality alone, with no topological or volume assumptions. \emph{Theorem~\ref{thm:completeness}(b)} and \emph{Corollary~\ref{cor:full}} are proved in Section~\ref{sec:entrychart} using Appendix~\ref{app:cubic}, which gives a self-contained proof of cubic volume growth and Euclidean rescaled annuli under the curvature-derivative bounds earned from the stationary harmonic map, without importing external collapse or fibration theorems.
\end{itemize}

\section{The orbit equations}\label{sec:orbit}

Our curvature convention is $R(X,Y)=[D_X,D_Y]-D_{[X,Y]}$, with $\Ric(Y,Y)$ the trace of $X\mapsto R(X,Y)Y$, and Laplacians are traces of Hessians. On the orbit space introduce
\begin{equation}
 T=2(\dd Z\cdot\dd Z-\dd\chi\otimes\dd\chi),\qquad
 \lambda=\tr_\gamma T ,
 \label{eq:T}
\end{equation}
where $(\dd Z\cdot\dd Z)_{ij}=\rd_i Z\cdot\rd_j Z$. The stationary vacuum equations reduce on the orbit space to
\begin{equation}
 \Ric_\gamma=T,\qquad \Delta_\gamma Z=2\lambda Z .
 \label{eq:orbit}
\end{equation}
We record the reduction in both directions because the twist sign, the factor $2$, and the divergence identity derived from $\Delta_\gamma Z=2\lambda Z$ prior to $\Ric_\gamma=T$ are all used below.

Put $f=\sqrt V=u$, $q=V^{-1}\gamma$, $F=\dd\alpha$ and $e=f^{-1}\rd_t$. For stationary horizontal lifts $A,B$, the vertical part of $[A,B]$ is $-fF(A,B)e$ and $[A,e]=-A(\log f)e$. The Koszul formula gives
\begin{align*}
 \nabla_A B&=D^q_A B-\tfrac f2 F(A,B)e,&
 \nabla_A e&=-\tfrac f2 F(A,\cdot)^{\sharp_q},\\
 \nabla_e A&=\nabla_A e+A(\log f)e,&
 \nabla_e e&=\operatorname{grad}_q\log f .
\end{align*}
Contracting curvature in a $q$-orthonormal frame gives the horizontal, vertical and mixed vacuum equations
\begin{align*}
 0&=(\Ric_q)_{ij}-f^{-1}(D_q^2 f)_{ij}+\tfrac12 f^2 F_{ik}F_j{}^k,\\
 0&=f^{-1}\Delta_q f+\tfrac14 f^2 F_{ij}F^{ij},\qquad
 0=\dd(f^3 *_q F),
\end{align*}
where indices on $F$ are raised with $q$ and the mixed Ricci component is $(2f^2)^{-1}D_q^j(f^3F_{ji})$. Since $f^3 *_q F=V^2 *_\gamma F$ in dimension three, the mixed equation yields $\dd\omega=-V^2 *_\gamma F$ on any simply connected domain (or locally on $\mathcal M$). Substituting $F=-f^{-3}*_q\dd\omega$, using $\dd F=0$ and passing to $\gamma=f^2 q$ via
\[
 \Ric_\gamma=\Ric_q-f^{-1}D_q^2 f+2f^{-2}\dd f\otimes\dd f-f^{-1}(\Delta_q f)q
\]
gives the Ernst system
\begin{align}
 \Ric_\gamma&=\frac{\dd V\otimes\dd V+\dd\omega\otimes\dd\omega}{2V^2},
 \label{eq:ernstric}\\
 V\Delta_\gamma V&=|\dd V|_\gamma^2-|\dd\omega|_\gamma^2,\qquad
 V\Delta_\gamma\omega=2\langle\dd V,\dd\omega\rangle_\gamma .
 \label{eq:ernst}
\end{align}
Every step reverses wherever the closed two-form $F=-V^{-2}*_\gamma\dd\omega$ admits a global primitive $\alpha$.

In~\eqref{eq:potentials} one has
\begin{equation}
 B=2(\chi+Z_M)=V^{-1},\qquad \omega=2Z_J/B .
 \label{eq:recover}
\end{equation}
Direct differentiation identifies $T$ with the right-hand side of~\eqref{eq:ernstric}, and the product rule identifies~\eqref{eq:ernst} with $\Delta_\gamma B=2\lambda B$ and $\Delta_\gamma Z_J=2\lambda Z_J$. Writing $Y_{\mathrm H}=(Z_M,Z_J,\chi)$ with the Minkowski form $\langle\cdot,\cdot\rangle_{2,1}$ of signature $(+,+,-)$, applying $\Delta_\gamma$ to $\langle Y_{\mathrm H},Y_{\mathrm H}\rangle_{2,1}=-1/4$ gives
\[
 \langle Y_{\mathrm H},\Delta_\gamma Y_{\mathrm H}-2\lambda Y_{\mathrm H}\rangle_{2,1}=0
\]
because $\half\Delta_\gamma\langle Y_{\mathrm H},Y_{\mathrm H}\rangle_{2,1}=\langle Y_{\mathrm H},\Delta_\gamma Y_{\mathrm H}\rangle_{2,1}+\half\lambda=0$. Since $\chi>0$ and $B>0$, the full vector equation $\Delta_\gamma Y_{\mathrm H}=2\lambda Y_{\mathrm H}$ follows from its two $Z$ components (or from its $B,Z_J$ components). Even before $\Ric_\gamma=T$ is imposed, $\Delta_\gamma Y_{\mathrm H}=2\lambda Y_{\mathrm H}$ implies the conservation law
\begin{equation}
 \operatorname{div}_\gamma(T-\half\lambda\gamma)
 =2\langle\Delta_\gamma Y_{\mathrm H},\dd Y_{\mathrm H}\rangle_{2,1}=0 .
 \label{eq:cons}
\end{equation}

\section{Keeping every harmonic and choosing the radius}\label{sec:quotient}

Write $s=r^2=x\cdot x$, $E=x^i\rd_i$ and $\Delta_\delta$ for the flat Laplacian on $\R^3$. In each homogeneous degree, symmetric tensors with a metric factor are the orthogonal complement of the symmetric trace-free tensors. Preserving every prescribed trace-free Taylor tensor when solving $\Delta_\delta u=f$ therefore means choosing the unique correction whose homogeneous terms are all divisible by $s$. Indeed, for any homogeneous polynomial $P$ of degree $\ell=n-2j$,
\begin{equation}
 \Delta_\delta(s^j P)=2j(2n-2j+1)s^{j-1}P+s^j\Delta_\delta P ,
 \label{eq:monlap}
\end{equation}
so no nonzero harmonic polynomial is divisible by $s$: if $s^j$ ($j\ge1$) were the highest power of $s$ dividing a harmonic polynomial, \eqref{eq:monlap} would make $s$ divide the quotient $P$.

Applied to a homogeneous harmonic polynomial $H$ of degree $n$, the $s$-divisible inverse produces $sH/(4n+6)$, whose denominator gains only one power of $n$, whereas $\Delta_g-\Delta_\delta$ contains second derivatives. Charging simple monomial representations $\sum c_{\alpha j}x^\alpha s^j$ by $|c_{\alpha j}|(n+1)^2$ fails already on $H=(x_1+\mathrm i x_2)^n$, where both $H$ and $sH$ have unweighted cost $2^n$ (attained by evaluation at $(1,-\mathrm i,1)$), giving unbounded ratios $(n+3)^2/(4n+6)$. Charging powers of $s$ by a reciprocal binomial coefficient restores the full two-derivative gain.

\begin{lemma}\label{lem:norms}
For $p\in\{0,1,2\}$, define the norm $\|f\|_{X_p}$ of a formal series $f(x)=\sum_{n\ge0}f_n(x)$ as the infimum, over all representations $f_n(x)=\sum_{|\alpha|+2j=n}c_{\alpha j}x^\alpha s^j$, of
\begin{equation}
 \sum_{n\ge0}\;\sum_{|\alpha|+2j=n}|c_{\alpha j}|\frac{(n+1)^p}{\binom{n}{j}} .
 \label{eq:qnorm}
\end{equation}
The spaces $X_p$ of finite norm are unital commutative Banach algebras of real-analytic germs near $0\in\R^3$ with product constant $1$. Cartesian differentiation maps $X_p$ into $X_{p-1}$ with norm at most $3$ for $p=1,2$. The radial averages $(E+c)^{-1}$ ($c\ge1$) have norm at most $1$ on each $X_p$, and on series vanishing through degree one $(E-1)^{-1}$ maps $X_0$ into $X_1$ with norm at most $3$. Finally, the unique right inverse $\LL$ of $\Delta_\delta$ whose range has every homogeneous term divisible by $s$ maps $X_0$ into $X_2$ with operator norm $3/4$.
\end{lemma}

\begin{proof}
Each $X_p$ is the quotient of a weighted $\ell^1$ space by the closed kernel of the degree-by-degree evaluation map into formal power series. Since $\binom{n}{j}\le2^n$ and $|x^\alpha s^j|\le(\max_i|x_i|)^{|\alpha|}(3\max_i|x_i|^2)^j$, every representation of finite norm converges normally on the complex polydisc $\max_i|z_i|<1/(2\sqrt3)$ to a holomorphic germ. Submultiplicativity with constant $1$ follows from Vandermonde's inequality $\binom{n}{j}\binom{m}{k}\le\binom{n+m}{j+k}$ together with $n+m+1\le(n+1)(m+1)$.

For $\rd_a(x^\alpha s^j)$ with $|\alpha|+2j=n\ge1$, when the derivative lands on $x^\alpha$ ($j<n$) the binomial ratio is $\binom{n}{j}/\binom{n-1}{j}=n/(n-j)$ and the sum of the three exponents $\alpha_a$ is $n-2j\le n-j$, contributing at most $n$ in weight zero. When it lands on $s^j$ ($j\ge1$), $\rd_a(s^j)=2jx_a s^{j-1}$ has binomial ratio $\binom{n}{j}/\binom{n-1}{j-1}=n/j$ and coefficient $2j$, contributing $2n$ in weight zero. Since $n^p\le(n+1)^p$ for $p=1,2$, each $\rd_a:X_p\to X_{p-1}$ has norm at most $3$. In homogeneous degree $n$, $(E+c)^{-1}$ ($c\ge1$) divides by $n+c\ge1$, and for $n\ge2$ one has $(n+1)/(n-1)\le3$.

For an input monomial $x^\alpha s^{j-1}$ of total degree $n-2$ ($j\ge1$, $\ell=|\alpha|=n-2j$), set
\[
 w=\frac{x^\alpha s^j}{2j(2n-2j+1)},\qquad
 \Delta_\delta w=x^\alpha s^{j-1}+\frac{s^j\Delta_\delta x^\alpha}{2j(2n-2j+1)}
\]
by~\eqref{eq:monlap}. Relative to the $X_0$ cost $1/\binom{n-2}{j-1}$ of $x^\alpha s^{j-1}$, the $X_2$ cost of $w$ is
\[
 \frac{(n+1)^2}{2j(2n-2j+1)}\frac{\binom{n-2}{j-1}}{\binom{n}{j}}
 =\frac{(n+1)^2(n-j)}{2(2n-2j+1)n(n-1)}
 \le\frac{(n+1)^2}{4n(n-1)} ,
\]
where the exact ratio equals $3/4$ at $(n,j)=(2,1)$ and $8/15$ at $(n,j)=(3,1)$, while the upper bound is at most $25/48$ for all $n\ge4$. The defect $s^j\Delta_\delta x^\alpha/[2j(2n-2j+1)]$ vanishes for $\ell<2$, while for $\ell\ge2$ the sum of $\alpha_a(\alpha_a-1)$ is at most $\ell(\ell-1)$, giving relative $X_0$ cost at most
\[
 \frac{\ell(\ell-1)}{2j(2n-2j+1)}\frac{\binom{n-2}{j-1}}{\binom{n-2}{j}}
 =\frac{\ell(\ell-1)}{2(2n-2j+1)(n-j-1)}<\frac14
\]
since $\ell\le n-j-1$ for $j\ge1$. Iterating on the negative defect terminates in at most $\lfloor\ell/2\rfloor$ steps on each homogeneous polynomial because the exponent outside $s$ drops by two at each step; uniqueness in~\eqref{eq:monlap} makes $\LL$ linear and representation-independent. For $n\ge4$ the geometric sum has ratio $<1/4$, hence $X_2$ cost at most $(25/48)/(1-1/4)=25/36<3/4$. At $n=2$ the constant input $1$ lifts to $s/6$ at cost $3/4$. The functional $f\mapsto f_2(1,0,0)$ has norm at most $2/9$ by~\eqref{eq:qnorm} and takes the value $1/6$ on $s/6$, proving sharpness.
\end{proof}

Every real-analytic germ near $0$ belongs to $X_2$ after a sufficiently small dilation $x\mapsto\epsilon x$, using the pure Taylor representation ($j=0$). This already suffices to place any analytic completion into radial geodesic gauge and to read off the effect of changing the origin.

\begin{lemma}\label{lem:radius}
In any analytic conformal completion~\eqref{eq:completion} of a solution of~\eqref{eq:orbit}, and for every covector $v\in T_i^*$, there exists a unique real-analytic germ $\kappa$ near $i$ with $\kappa(i)=0$ and $\dd\kappa(i)=v$ such that $e^\kappa\Omega$ equals squared geodesic distance from $i$ for the rescaled metric $e^{2\kappa}h$.
\end{lemma}

\begin{proof}
Work in $h$-normal coordinates $x$ at $i$ with $h(i)=\delta$. Since $Z=\Omega^{1/2}\phi$ and $\chi=(1/4+\Omega\,\phi\cdot\phi)^{1/2}$ is analytic, $\Omega T$ is analytic and vanishes at least quadratically at $x=0$. The conformal Ricci formula between $\gamma=\Omega^{-2}h$ and $h$ reads
\[
 \Omega T=\Omega\Ric_h+D_h^2\Omega+\left(\Delta_h\Omega-\frac{2|\dd\Omega|_h^2}{\Omega}\right)h .
\]
Taking the $h$-trace shows that $Q=|\dd\Omega|_h^2/(4\Omega)$ extends analytically across $0$. Evaluating the trace-free part at degree one shows that the cubic Taylor term $P_3$ of $\Omega$ has vanishing trace-free flat Hessian; any homogeneous cubic with $\STF(\rd^2 P_3)=0$ vanishes identically by symmetry of $\rd^3 P_3$. Hence $\Omega=s+O(|x|^4)$ and $Q=1+O(|x|^2)$.

Let $B=\half\operatorname{grad}_h\Omega-E$, a vector field with analytic coefficients vanishing at least quadratically. Expanding $|\dd(e^\kappa\Omega)|_{e^{2\kappa}h}^2=4e^\kappa\Omega$ as $|\dd\Omega|_h^2+2\Omega\langle\dd\Omega,\dd\kappa\rangle_h+\Omega^2|\dd\kappa|_h^2=4\Omega e^\kappa$, dividing by $4\Omega$ and substituting $\half\langle\dd\Omega,\dd\kappa\rangle_h=(E+B)\kappa$ gives
\begin{equation}
 (E-1)\kappa=1-Q-B\kappa+(e^\kappa-1-\kappa)-\tfrac14\Omega|\dd\kappa|_h^2 .
 \label{eq:eikonal}
\end{equation}
For any series $\kappa$ with $\kappa(0)=0$, every term on the right-hand side of~\eqref{eq:eikonal} starts at degree two or higher. Dilating $h_\epsilon(x)=h(\epsilon x)$ and $\Omega_\epsilon(x)=\epsilon^{-2}\Omega(\epsilon x)$ makes $1-Q_\epsilon\to0$, $B_\epsilon\to0$ and $\Omega_\epsilon\to s$ in $X_0$ as $\epsilon\downarrow0$. By Lemma~\ref{lem:norms}, the map sending $\tilde\kappa$ (with $\tilde\kappa(0)=0$) to $\epsilon v\cdot x+(E-1)^{-1}[\text{rhs}_\epsilon(\tilde\kappa)]$ contracts a small ball of zero-constant series in $X_1$ into itself once $\epsilon$ is small, and degree-by-degree recursion gives uniqueness among all formal series with $\kappa(0)=0$ and $\dd\kappa(0)=v$. Undoing the dilation gives the unique analytic germ $\kappa$. Off $i$, the function $\tilde r=\sqrt{e^\kappa\Omega}$ satisfies $|\dd\tilde r|_{e^{2\kappa}h}=1$; its unit-speed descending gradient curves from a small ball reach $i$ at length $\tilde r$, while no curve to $i$ can be shorter since $|\dd\tilde r|=1$. Thus $e^\kappa\Omega$ is squared $e^{2\kappa}h$-distance to $i$.
\end{proof}

\begin{lemma}\label{lem:conformal}
Under $\Omega\mapsto e^\kappa\Omega$, $h\mapsto e^{2\kappa}h$ and $\phi\mapsto e^{-\kappa/2}\phi$ with $\kappa(i)=0$ and $\dd\kappa(i)=v$, the moments $P_n(i)$ in~\eqref{eq:recursion} are unchanged when $v=0$. For general $v$, writing $P_n(i;t)$ for the moments along $\kappa_t=t\kappa$, one has
\begin{equation}
 \frac{\dd}{\dd t}P_0(i;t)=0,\qquad
 \frac{\dd}{\dd t}P_n(i;t)=-a_n\,v\,P_{n-1}(i;t)\quad(n\ge1)
 \label{eq:trans}
\end{equation}
in the symmetric trace-free product at $i$. In particular, vanishing of the full list and the least occupied rank $\ell$ are independent of the origin.
\end{lemma}

\begin{proof}
The symmetric trace-free product is commutative and associative because final trace-free symmetrization annihilates antisymmetric parts and every intermediate trace term carrying a metric factor; since $D_h h=0$, $\D_h$ is a derivation of this product. Along $h_t=e^{2t\kappa}h$ and $\phi_t=e^{-t\kappa/2}\phi$, the conformal connection formula on a covariant rank-$k$ symmetric trace-free tensor $A$ and the three-dimensional conformal Ricci formula give
\begin{equation}
 \D_{h_t}A=\D_h A-2kt\,\dd\kappa\,A,\qquad
 S_{h_t}=S_h-t\D_h\dd\kappa+t^2(\dd\kappa)^2 ,
 \label{eq:conformal}
\end{equation}
where both metrics define the same trace-free projection on covariant tensors. Differentiating~\eqref{eq:recursion} in $t$ yields by induction
\[
 \dot P_n=-\half\kappa P_n-a_n\,\dd\kappa\,P_{n-1}\qquad(n\ge0,\ a_0=0),
\]
because $\dot S_{h_t}=-\D_{h_t}\dd\kappa$ cancels the derivative of $\dd\kappa$ from $\D_{h_t}\dot P_{n-1}$, the $S_{h_t}P_{n-2}$ terms cancel by~\eqref{eq:recursion}, and $a_n+2n+\half=a_{n+1}$. Evaluating at $i$ where $\kappa(i)=0$ gives~\eqref{eq:trans}. Integrating the triangular linear system~\eqref{eq:trans} from $t=0$ to $t=1$ fixes $P_n(i;t)\equiv0$ for all $n<\ell$ and fixes $P_\ell(i;1)=P_\ell(i;0)$.
\end{proof}

\section{Equations along the rays}\label{sec:rays}

In any radial chart around $i$---obtained either from Lemma~\ref{lem:radius} with $v=0$ in normal coordinates of $g=e^{2\kappa}h$, where $g-I=O(r^2)$ and $U=e^{-\kappa/2}\phi$ are analytic, or by inverting~\eqref{eq:entry} via $x=y/R^2$, $r=|x|$, $g=r^4\gamma$ and $U=Z/r$---one has on a punctured ball
\begin{equation}
 \gamma=r^{-4}g,\quad Z=rU,\quad g_{ij}x^j=x_i,\quad
 g-I=O_5(r^{3/2}),\quad U=O_5(1),
 \label{eq:radial}
\end{equation}
where indices on $x$ are lowered with $\delta$ and reflection in the Jacobian of inversion preserves $g_{ij}x^j=x_i$.

In the gauge~\eqref{eq:radial}, write $X=x^i\rd_i$ when inserting the radial vector field into tensors, $b=x_i\dd x^i$, $s=r^2$, and let $E=x^i\rd_i$ act componentwise in Cartesian coordinates. Set
\[
 \begin{gathered}
 W=Eg,\qquad \Sigma=\tr_g W,\qquad p=U\cdot U,\qquad v=\half\dd p,\\
 d=1+4sp,\qquad \Pi=\frac{p+Ep}{d},\qquad H=\dd U\cdot\dd U-\frac{4s}{d}\,v\otimes v .
 \end{gathered}
\]
Writing $bb=b\otimes b$ and $bv+vb=b\otimes v+v\otimes b$, substitution of $Z=rU$ and $\chi=\sqrt d/2$ into~\eqref{eq:T} gives
\begin{equation}
 T=2\left(\frac{p}{sd}\,bb+\frac{bv+vb}{d}+sH\right),\qquad
 \tau=\tr_g T=2(\Pi+s\tr_g H).
 \label{eq:radialT}
\end{equation}
For any symmetric two-tensor $D$, define
\[
 \K(D)=sD+D(X,X)g-b\otimes D(X,\cdot)-D(X,\cdot)\otimes b-\half(\tr_g D)(sg-bb).
\]
One checks directly that $\K(D)(X,\cdot)=0$ and $\tr_g\K(D)=D(X,X)$, and that~\eqref{eq:radialT} gives the regular expression
\begin{equation}
 \K(T)=\Pi(sg-bb)+2s\K(H).
 \label{eq:KT}
\end{equation}

\begin{proposition}\label{prop:rays}
On a punctured ball in the gauge~\eqref{eq:radial}, the orbit equations~\eqref{eq:orbit} are equivalent to
\begin{align}
 (E-1)W&=-2\K(T)+\half Wg^{-1}W,\qquad g=\delta+E^{-1}W,
 \label{eq:metric}\\
 \Delta_g U&=\left(2\tau-\frac{\Sigma}{2s}\right)U ,
 \label{eq:potential}
\end{align}
where $E^{-1}W(x)=\int_0^1 W(tx)\,\dd t/t$.
\end{proposition}

\begin{proof}
From $g(X,\cdot)=b=\half\dd s$ one obtains $WX=0$ by differentiating $g_{ij}x^j=x_i$ and $D_g^2 s=2g+W$ by Lie differentiation along $X$. Conformal transformation between $g$ and $\gamma=s^{-2}g$ gives
\begin{equation}
 \Ric_\gamma=\Ric_g+\frac{W+\Sigma g}{s},\qquad
 \Delta_\gamma(rU)=r^5\left(\Delta_g U+\frac{\Sigma}{2s}U\right).
 \label{eq:transform}
\end{equation}
Since $\lambda=s^2\tau$, the potential equation in~\eqref{eq:orbit} is equivalent to~\eqref{eq:potential}. In three dimensions, vanishing of the Weyl tensor gives $g(R_g(\cdot,X)X,\cdot)=\K(\Ric_g)$. Writing $C=D^g X=I+\half g^{-1}W$, the geodesic relation $D^g_X X=X$ gives $R_g(\cdot,X)X=C-C^2-D^g_X C$; since the Christoffel matrix along $X$ in Cartesian coordinates is $C-I$, which commutes with $C$, one has $D^g_X C=EC$ and hence
\begin{equation}
 \K(\Ric_g)=-\half(E+1)W+\tfrac14 Wg^{-1}W .
 \label{eq:jacobi}
\end{equation}
Because $\K((W+\Sigma g)/s)=W$, applying $\K$ to the first equation of~\eqref{eq:transform} gives~\eqref{eq:metric}.

Conversely, suppose~\eqref{eq:metric}--\eqref{eq:potential} hold under~\eqref{eq:radial}. Pass to physical coordinates $y=x/s$, $R=|y|=1/r$, where the inversion Jacobian reflection $\Sigma=I-2xx^t/s$ commutes with $g(x)$ by $g_{ij}x^j=x_i$ so that the matrix of $\gamma$ equals $\Sigma g(x)\Sigma=g(x)$, giving $\gamma=\dd R^2+\gamma_{AB}\dd\theta^A\dd\theta^B$ in spherical polar coordinates ($\gamma_{RR}=1$, $\gamma_{RA}=0$) with $\gamma-I=O_5(R^{-3/2})$ and $Z=O_5(R^{-1})$ in Cartesian coordinates. The residual $D=\Ric_\gamma-T$ satisfies $\K(D)=0$. Taking the trace gives $D_{RR}=0$ since $X=-R\rd_R$, and restricting to the angular planes gives $D_{AB}=v_0\gamma_{AB}$ for a scalar $v_0$. By~\eqref{eq:cons} (which uses only~\eqref{eq:potential}) and the contracted Bianchi identity, the trace reversal $Q=D-\half(\tr_\gamma D)\gamma$ satisfies $\operatorname{div}_\gamma Q=0$, with components $Q_{RR}=-v_0$, $Q_{RA}=D_{RA}$ and $Q_{AB}=0$. With $\mathcal J=\sqrt{\det\gamma_{AB}}$, the coordinate divergence reads
\[
 \rd_i(\mathcal J Q^i{}_j)=\half\mathcal J Q^{ik}\rd_j\gamma_{ik}=0 ,
\]
where the right-hand side vanishes identically because $\gamma_{RR}=1$, $\gamma_{RA}=0$ and $Q^{AB}=0$. For $j=A$ in any regular angular chart this gives $\rd_R(\mathcal J D_{RA})=0$. Under~\eqref{eq:radial}, $|\Ric_\gamma|_\gamma=O(R^{-7/2})$ and $|T|_\gamma=O(R^{-4})$, so $|D|_\gamma=O(R^{-7/2})$ in Cartesian frames and $D_{RA}=O(R^{-5/2})$ in angular coordinates while $\mathcal J=O(R^2)$; hence $\mathcal J D_{RA}=O(R^{-1/2})\to0$ as $R\to\infty$, giving $D_{RA}=0$. Substituting $D_{RA}=0$ into the $j=R$ divergence equation $\rd_R(\mathcal J Q^R{}_R)+\rd_A(\mathcal J\gamma^{AB}D_{RB})=0$ then gives $\rd_R(\mathcal J v_0)=0$, and $v_0=O(R^{-7/2})$ forces $\mathcal J v_0=O(R^{-3/2})\to0$, hence $v_0=0$ and $D=0$.
\end{proof}

For analytic fields in radial gauge, working modulo the trace ideal $(s)$ immediately collapses the Hansen recursion; compare the static calculation in~\cite[Theorem~2]{herberthson}.

\begin{lemma}\label{lem:highest}
For any real-analytic pair $(g,U)$ in the gauge~\eqref{eq:radial} with $g-I=O(r^2)$ solving~\eqref{eq:metric}, the power series $\Sigma$ is divisible by $s=r^2$, and
\begin{equation}
 (\D_g^j S_g)(i)=0\quad(j\ge0),\qquad
 (M_n,J_n)=\STF_\delta\,\rd^n U(0)\quad(n\ge0).
 \label{eq:highest}
\end{equation}
\end{lemma}

\begin{proof}
Work modulo the polynomial $s=\sum_i(x^i)^2$ in each homogeneous degree. By~\eqref{eq:KT}, $\K(T)\equiv -\Pi\,bb\pmod s$. Since $W$ starts at degree two, in degree $k\ge2$ the quadratic term $Wg^{-1}W$ in~\eqref{eq:metric} involves only earlier homogeneous components of $W$; assuming inductively that those are scalar multiples of $bb$ modulo $s$, their product vanishes modulo $s$ because $b^t g^{-1}b=b^t x=s$. Dividing by $k-1\ge1$ preserves divisibility, so $W\equiv a(x)\,bb\pmod s$ for a formal scalar series $a$, and $\Sigma=\tr_g W\equiv a(x)b^t g^{-1}b\equiv0\pmod s$.

By~\eqref{eq:jacobi}, $\Ric_g(X,X)=\tr_g\K(\Ric_g)\equiv0\pmod s$, hence $S_g(X,X)\equiv0\pmod s$. Because $D^g_X X=X$, the radial lines $x=t\xi$ are $g$-geodesics with parallel tangent $\xi$, so $x$ are $g$-normal coordinates at $i$ and the homogeneous term of degree $j+2$ in $S_g(X,X)$ is $(\D_g^j S_g)(i)(x,\ldots,x)/j!$ modulo $s$. A homogeneous symmetric tensor has vanishing trace-free part precisely when its contraction on $x^{\otimes(j+2)}$ is divisible by $s$, giving $(\D_g^j S_g)(i)=0$ for every $j\ge0$. Every curvature term in the iterated recursion~\eqref{eq:recursion} therefore vanishes at $i$ by the Leibniz rule, and radial Taylor expansion of $U$ gives $(M_n,J_n)=\STF_\delta\,\rd^n U(0)$.
\end{proof}

Consequently, in radial gauge the unique harmonic component of degree $n$ in the Taylor expansion of $U$ is
\begin{equation}
 U_n^0(x)=\frac1{n!}(M_n,J_n)(x,\ldots,x).
 \label{eq:free}
\end{equation}
If $(h,\Omega,\phi)$ is any analytic completion, Lemma~\ref{lem:radius} with $v=0$ places it into radial gauge without altering $(M_n,J_n)$ by Lemma~\ref{lem:conformal}; Cauchy estimates on the analytic germ $U$ together with the bound $3^n$ on the number of ordered components at rank $n$ and contractivity of $\STF_\delta$ in the Hilbert--Schmidt norm immediately yield the factorial necessity bound~\eqref{eq:bound}.

\section{Factored radial integration and prescribed moments}\label{sec:prescription}

Even when $\Sigma$ is divisible by $s$, mere divisibility does not bound $\Sigma/s$ in $X_1$: on $H=(x_1+\mathrm i x_2)^n$, $\|sH\|_{X_1}\le(n+3)2^n/(n+2)$ while $\|H\|_{X_1}=(n+1)2^n$ (attained by evaluation at $(1,-\mathrm i,0)$, where $s=0$). Instead we factor out $s$ and $xx^t$ as we integrate the radial metric equation. We state this metric contraction for a general triple of Banach algebras so that it applies both to the quotient-binomial spaces of Lemma~\ref{lem:norms} and, in Sections~\ref{sec:regular}--\ref{sec:analytic}, to H\"older and Cauchy-majorant spaces on the unit ball.

Notice that~\eqref{eq:metric}--\eqref{eq:potential} are invariant under the rescaling
\begin{equation}
 g_\epsilon(x)=g(\epsilon x),\qquad U_\epsilon(x)=\epsilon U(\epsilon x),
 \label{eq:dilate}
\end{equation}
under which $\Pi,\tau$ acquire $\epsilon^2$, $H$ acquires $\epsilon^4$, $W$ is unchanged at $\epsilon x$, and the moments scale by $\epsilon^{n+1}$.

\begin{lemma}\label{lem:common}
Let $X_2\subset X_1\subset X_0$ be unital commutative Banach algebras of functions on the unit ball or convergent power series around $0$ such that point or coefficient evaluations are continuous and separate elements, inclusions and the coordinate functions $x^i$ are bounded, $\rd_a:X_p\to X_{p-1}$ ($p=1,2$) are bounded, and the radial averages $(E+c)^{-1}f(x)=\int_0^1 t^{c-1}f(tx)\,\dd t$ ($c=1,2$) are bounded on $X_1$. For $U$ in a ball $\|U\|_{X_2}\le\delta$ of sufficiently small radius $\delta>0$, the radial metric equation~\eqref{eq:metric} admits a solution with $W,g-I,\Sigma/s\in X_1$ of norm $O(\delta^2)$, depending real-analytically on $U$ with Lipschitz constant $O(\delta)$, and satisfying $g_{ij}x^j=x_i$. With this $g$, the potential equation~\eqref{eq:potential} takes the form
\begin{equation}
 \Delta_\delta U=\mathcal F(U):=\left(2\tau-\frac{\Sigma}{2s}\right)U+(\Delta_\delta-\Delta_g)U ,
 \label{eq:nonlinear}
\end{equation}
where $\mathcal F$ maps $\|U\|_{X_2}\le\delta$ real-analytically into $X_0$ with $\|\mathcal F(U)\|_{X_0}=O(\delta^3)$ and Lipschitz constant $O(\delta^2)$.
\end{lemma}

\begin{proof}
Seek a symmetric matrix $A\in X_1^{3\times3}$ and scalar $z\in X_1$ obeying the closed linear constraint $Ax=-zx$ and
\begin{equation}
 \begin{aligned}
 W&=sA+zxx^t,\qquad g=I+s(E+2)^{-1}A+\big[(E+2)^{-1}z\big]xx^t,\\
 (E+1)A&=-2\Pi g-4\K(H)+\half sAg^{-1}A,\qquad
 (E+1)z=2\Pi-\half sz^2 .
 \end{aligned}
 \label{eq:factored}
\end{equation}
Whenever $Ax=-zx$, the averages $(E+c)^{-1}$ preserve $[(E+c)^{-1}A]x=-[(E+c)^{-1}z]x$, whence $gx=x$, $g^{-1}x=x$, $Wx=0$, and
\[
 Wg^{-1}W=s^2 Ag^{-1}A-sz^2 xx^t .
\]
Because $(E-1)(sA)=s(E+1)A$ and $(E-1)(zxx^t)=[(E+1)z]xx^t$, \eqref{eq:factored} implies~\eqref{eq:metric} and gives $\Sigma/s=\tr_g A+z\in X_1$ without dividing by $s$. Furthermore, since $\K(H)x=0$ and $(Ag^{-1}A)x=z^2 x$, applying the right-hand side of the $(E+1)A$ equation to $x$ yields $-(2\Pi-\half sz^2)x$, so the joint fixed-point map preserves the closed subspace $\{Ax=-zx\}$.

For $\|U\|_{X_2}\le\delta$ and $\|(A,z)\|_{X_1}\le b$ small, algebra bounds and convergent Neumann series for $(1+4sp)^{-1}$ and $g^{-1}$ give $\|\Pi\|_{X_1},\|H\|_{X_1},\|\K(H)\|_{X_1}=O(\delta^2)$ since $\dd U\in X_1$. Thus the right-hand sides for $(E+1)A$ and $(E+1)z$ lie in $X_1$ with norm $C(\delta^2+b^2)$ and Lipschitz constant $C(\delta^2+b)$, contracting the ball $b=C'\delta^2$ in $X_1$ for small $\delta$ and depending analytically on $U$ (by uniform contraction on complexified balls) with Lipschitz constant $O(\delta)$. Finally, $g^{-1}-I\in X_1$ and the Christoffel symbols of $g$ in $X_0$ both have norm $O(\delta^2)$ and Lipschitz constant $O(\delta)$, while $\rd U\in X_1$ and $\rd^2 U\in X_0$ have norm $O(\delta)$, yielding~\eqref{eq:nonlinear} with $\|\mathcal F(U)\|_{X_0}=O(\delta^3)$ and Lipschitz constant $O(\delta^2)$.
\end{proof}

\begin{proposition}\label{prop:construction}
For any pair of symmetric trace-free tensor sequences $(M_n,J_n)_{n\ge0}$ satisfying~\eqref{eq:bound} (with either monopole arbitrary at this stage), the harmonic series $U^0=\sum_{n\ge0}U_n^0$ of~\eqref{eq:free} determines a unique real-analytic radial solution $(g,U)$ of~\eqref{eq:metric}--\eqref{eq:potential} near $0\in\R^3$ with $g-I=O(r^2)$ and $\STF_\delta\,\rd^n U(0)=(M_n,J_n)$ for all $n\ge0$. Moreover, $(g,U)$ converges and $g$ remains positive definite on $r<1/[K_0(C+L)]$ for a universal constant $K_0>0$.
\end{proposition}

\begin{proof}
Take the spaces $X_0,X_1,X_2$ of Lemma~\ref{lem:norms}, which satisfy all hypotheses of Lemma~\ref{lem:common}. By Cauchy--Schwarz on the $3^n$ ordered components of a rank-$n$ tensor $T_n$, $\frac1{n!}\sum_{i_1,\ldots,i_n}|T_{n,i_1\cdots i_n}|\le\frac{3^{n/2}}{n!}|T_n|$, and collecting like monomials $x^\alpha$ does not increase the coefficient sum. Hence under dilation~\eqref{eq:dilate}, $U_\epsilon^0(x)=\epsilon U^0(\epsilon x)$ satisfies
\[
 \|U_\epsilon^0\|_{X_2}\le\epsilon C\sum_{n\ge0}(n+1)^2(\sqrt3\,\epsilon L)^n .
\]
Choosing $\epsilon=c_0/(C+L)$ with a sufficiently small universal $c_0>0$ makes $\|U_\epsilon^0\|_{X_2}\le\delta/2$, where $\delta$ is small enough that $\|\LL\mathcal F(U)\|_{X_2}\le\frac34\|\mathcal F(U)\|_{X_0}\le\delta/2$ and $\LL\mathcal F$ has Lipschitz constant $\le1/2$ on $\|U\|_{X_2}\le\delta$. The fixed-point map
\[
 U\longmapsto U_\epsilon^0+\LL\mathcal F(U)
\]
then has a unique fixed point in $\|U\|_{X_2}\le\delta$. Since every homogeneous term of $\LL\mathcal F(U)$ is divisible by $s$, the harmonic projection of degree $n$ in $U_\epsilon$ is $U_{\epsilon,n}^0$. Undoing~\eqref{eq:dilate} gives an analytic pair $(g,U)$ on $|x|_\infty<\epsilon/(2\sqrt3)$ (hence on $r<1/[K_0(C+L)]$) solving~\eqref{eq:orbit} on the punctured ball by Proposition~\ref{prop:rays} and realizing $(M_n,J_n)$ by Lemma~\ref{lem:highest}.

For uniqueness among all real-analytic radial solutions, any analytic competitor $(g',U')$ with $g'-I=O(r^2)$ and the same harmonic series $U^0$ satisfies $(n-1)W'_n=[-2\K(T')+\half W'(g')^{-1}W']_n$ for each homogeneous degree $n\ge2$, which determines $W'_n$ and $g'_n=W'_n/n$ recursively from degrees $\le n-2$ of $U'$, and therefore agrees formally (hence identically) with the factored metric of Lemma~\ref{lem:common}; after a further dilation making $\|U'_\epsilon\|_{X_2}\le\delta$, $U'_\epsilon-U_\epsilon^0$ has every homogeneous term divisible by $s$ and solves $\Delta_\delta(U'_\epsilon-U_\epsilon^0)=\mathcal F(U'_\epsilon)$, so $U'_\epsilon=U_\epsilon^0+\LL\mathcal F(U'_\epsilon)$ coincides with the unique fixed point.
\end{proof}

\section{Spacetime lift, origin centering and Killing rigidity}\label{sec:lift}

We now complete the proof of Theorem~\ref{thm:moments} and record the smooth completion comparison also used in Theorem~\ref{thm:completion}.

Assume $J_0=0$ and let $(g,U)$ be the analytic radial solution of Proposition~\ref{prop:construction}. On the exterior $R=|y|=1/r>K_0(C+L)$ in physical coordinates $y=Rn$, $n\in\sph$, formulas~\eqref{eq:recover} and~\eqref{eq:free} give, with $m=M_0$,
\begin{equation}
 \gamma_{ij}=\delta_{ij}+O(R^{-2}),\qquad
 V=1-\frac{2m}{R}+O(R^{-2}),\qquad
 \omega=\frac{2J_1(n)}{R^2}+O(R^{-3}),
 \label{eq:falloff}
\end{equation}
with each Cartesian derivative gaining one power of $R^{-1}$. By~\eqref{eq:ernst}, the two-form $F=-V^{-2}*_\gamma\dd\omega$ is closed on the exterior and has Cartesian components $O(R^{-3})$, so in spherical coordinates $F_{RA}=O(R^{-2})$ and $F_{AB}=O(R^{-1})$. The radial integral
\begin{equation}
 \alpha_R=0,\qquad
 \alpha_A(R,n)=-\int_R^\infty F_{uA}(u,n)\,\dd u
 \label{eq:primitive}
\end{equation}
converges smoothly to a global one-form $\alpha$ of Cartesian size $O_k(R^{-2})$ for every $k\ge0$: differentiating in $R$ gives $(\dd\alpha)_{RA}=F_{RA}$, while $\rd_A F_{uB}-\rd_B F_{uA}=\rd_u F_{AB}$ and $\lim_{u\to\infty}F_{AB}(u,n)=0$ give $(\dd\alpha)_{AB}=F_{AB}$. Reversing Section~\ref{sec:orbit} produces a smooth strictly stationary vacuum spacetime~\eqref{eq:spacetime} on $\R\times\{|y|\ge R_0\}$ whose rest-space metric $q=V^{-1}\gamma=\delta+O(R^{-1})$ is complete toward infinity and whose completion at $i$ ($x=0$) is given by $h=g$, $\Omega=r^2$ and $\phi=U$. Conversely, if $J_0\ne0$ in any analytic completion, then $\omega=2J_0/R+O(R^{-2})$ gives $\int_{|y|=R}F\to 8\pi J_0\ne0$ on outward-oriented spheres, obstructing any global one-form $\alpha$ with $\dd\alpha=F$ on the product end.

As an orientation check, the leading Cartesian shift in~\eqref{eq:primitive} is $2(J_1^\sharp\times y)\cdot\dd y/R^3$, which has zero radial component and whose Euclidean curl is $-2\operatorname{grad}_\delta(J_1(y)/R^3)$ (matching $-*_\delta\dd(2J_1(y)/R^3)$). On $t=0$ the induced spatial metric $k=V^{-1}\gamma-V\alpha\otimes\alpha=(1+2m/R)\delta+O(R^{-2})$ has ADM flux
\[
 \lim_{R\to\infty}\frac1{16\pi}\int_{|y|=R}(\rd_j k_{ij}-\rd_i k_{jj})n^i\,\dd A_\delta
 =\lim_{R\to\infty}\frac1{16\pi}\int_{|y|=R}\left(\frac{4m}{R^2}+O(R^{-3})\right)\dd A_\delta=m ,
\]
while $\alpha=O_2(R^{-2})$ makes the second fundamental form $O(R^{-3})$, giving zero ADM linear momentum. On Schwarzschild of mass $m$ in radial coordinate $R=r_{\mathrm{areal}}-m$,
\begin{equation}
 V=\frac{R-m}{R+m},\qquad
 \gamma=\dd R^2+(R^2-m^2)\dd n^2,\qquad
 Z_M=\frac{mR}{R^2-m^2},\qquad Z_J=0 ,
 \label{eq:schwarz}
\end{equation}
where $\dd n^2$ is the unit round metric, giving $g=\delta-m^2(s\delta-bb)$ and $U_M=m/(1-m^2s)$, so $M_0=m$ and all higher moments vanish.

\begin{lemma}\label{lem:comparison}
An orbit isometry identifying the spatial infinities of two ends extends smoothly and conformally across the added points of any two smooth completed metrics $h,h'$ whose defining factors are $C^2$ and satisfy~\eqref{eq:completion}. Its conformal multiplier at the added point is one.
\end{lemma}

\begin{proof}
This implements Geroch's conformal-Laplacian comparison~\cite[Appendix]{geroch} (compare also van Voorthuizen~\cite[Theorem~2.6]{vv}). Let $F$ be the orbit isometry on a punctured neighborhood, extended continuously by $F(i)=i'$. With primes for the target completion, $F^*h'=w^4 h$ where $w^2=(\Omega'\circ F)/\Omega$. The Riemannian volume densities satisfy $F^*\dd\mathrm{vol}_{h'}=w^6\,\dd\mathrm{vol}_h$ for either orientation. Change of variables and finite $h'$-volume near $i'$ give $w\in L^6$ near $i$. On a small $h'$-ball around $i'$ rescaled to unit radius, boundary Schauder perturbation from the flat Laplacian produces four smooth solutions $v_0,\ldots,v_3$ of $(\Delta_{h'}-\tfrac18\Scal_{h'})v_a=0$ with $v_0>0$ and $(v_1/v_0,v_2/v_0,v_3/v_0)$ local coordinates at $i'$.

By conformal covariance of the three-dimensional Yamabe operator, each $u_a=w(v_a\circ F)$ solves $(\Delta_h-\tfrac18\Scal_h)u_a=0$ off $i$. Cutting off a test function across $[a,2a]$ around $i$ leaves commutator terms of $L^{6/5}$ norm $O(a^{-2}(a^3)^{5/6})=O(a^{1/2})\to0$ against $u_a\in L^6$, so $u_a$ solves the homogeneous elliptic equation distributionally across $i$, hence extends smoothly across $i$ with $u_0(i)>0$ by Harnack's inequality and the strong maximum principle (since $u_0\ge0$ is not identically zero). The quotients $u_j/u_0$ express $F$ smoothly across $i$; reversing roles gives a smooth inverse and smoothness of $w>0$. Comparing $(F^*D_{h'}^2\Omega')(i)=2(F^*h')(i)=2w(i)^4 h(i)$ with $D_h^2(w^2\Omega)(i)=2w(i)^2 h(i)$ using~\eqref{eq:completion} gives $w(i)^4=w(i)^2$ with $w(i)>0$, hence $w(i)=1$.
\end{proof}

We can now prove the marked bijection and canonical origin centering of Theorem~\ref{thm:moments}. If two marked analytic ends have the same moment list, applying Lemma~\ref{lem:radius} with $v=0$ in each completion produces radial-gauge analytic pairs $(g,U)$ with identical harmonic series $U^0$, hence equal germs $(g,U)$ by uniqueness in Proposition~\ref{prop:construction};~\eqref{eq:recover} and the common orientation give equal $(V,\omega,\dd\alpha)$, whose shift primitives $\alpha$ differ by $\dd f$ on the simply connected tail, i.e.\ by a change of time section $t\mapsto t+f$. Conversely, a marked spacetime isometry induces an orbit isometry preserving the normalized $(V,\omega)$; by Lemma~\ref{lem:comparison} (or analyticity of normal coordinates in radial gauge) the transition preserves the marking at $i$ up to $\Omega'\circ F=e^\kappa\Omega$ with $\kappa(i)=0$ and $\dd\kappa(i)=0$, leaving every moment invariant by Lemma~\ref{lem:conformal}.

To center the origin on any nonzero list with least occupied rank $\ell$, let $v=\dd\kappa(i)$ vary while $\kappa(i)=0$. By Lemma~\ref{lem:radius}, every $v\in E_0^*$ is realized within the same analytic completion (corresponding in physical coordinates to asymptotic translation by $-\half v^\sharp$). Integrating~\eqref{eq:trans} gives $P_\ell(i;1)=P_\ell(i;0)$ and
\[
 P_{\ell+1}(i;1)=P_{\ell+1}(i;0)-a_{\ell+1}\,L(v),\qquad
 L(v)=(v\,M_\ell,\;v\,J_\ell).
\]
The linear map $L:E_0^*\to\STF^{\ell+1}\oplus\STF^{\ell+1}$ is injective: if $v\ne0$, at least one component of $P_\ell=(M_\ell,J_\ell)$ is a nonzero homogeneous harmonic polynomial, hence nonzero modulo $s$, and since $s=x_1^2+x_2^2+x_3^2$ is irreducible in $\R[x_1,x_2,x_3]$, the quotient $\R[x]/(s)$ is an integral domain, so multiplication by $v\cdot x\ne0$ cannot lie in $(s)$, meaning $\STF(v\otimes P_\ell)\ne0$. Orthogonal projection of $P_{\ell+1}(i;0)$ onto $(\operatorname{im}L)^\perp$ in the Hilbert--Schmidt inner product therefore selects a unique $v$, characterized by the normal equation $\langle L(u),P_{\ell+1}(i;1)\rangle=0$ for all $u\in E_0^*$. Because $P_{\ell+1}$ is already symmetric trace-free, $\langle\STF(u\otimes M_\ell),M_{\ell+1}\rangle=u^a M_\ell^I M_{\ell+1,Ia}$, which is~\eqref{eq:orthogonal}. By~\eqref{eq:trans}, the entire centered moment list depends only on $v$, not on higher jets of $\kappa$.

To drop the marking on the Killing field in the unmarked classification, we establish Killing rigidity without assuming nonzero ADM mass.

\begin{lemma}\label{lem:Killing}
Suppose a smooth stationary product end has $\pg=\eta+O_2(R^{-\beta})$ in stationary Cartesian coordinates $(t,y)$ for some $\beta>0$. If the spacetime germ is nonflat, every Killing field $Y$ on a full product tail commutes with $K=\rd_t$, and every Killing field timelike throughout a full tail is a constant multiple of $K$.
\end{lemma}

\begin{proof}
Decrease $\beta$ if necessary so that $0<\beta<1$ and $1/\beta\notin\mathbb Z$. By the mass-independent radial Gronwall and transport estimates of Beig and Chru\'sciel~\cite[Proposition~2.1]{bc} applied on $t=0$ (and differentiated in $t$ via $\nabla\nabla Y=\Rm*Y$), every Killing field $Y$ has an asymptotic Lorentz-skew matrix $A_\infty$ such that
\[
 Y=A_\infty(0,y)+O(R^{1-\beta}),\qquad
 \rd Y=A_\infty+O(R^{-\beta}),\qquad
 \rd^2 Y=O(R^{-1-\beta}),
\]
and if $A_\infty=0$, backwards radial integration of $(Y,\nabla Y)$ from infinity shows that $Y=c_\infty+O(R^{-\beta})$ for a constant four-vector $c_\infty$, with $Y\equiv0$ whenever $c_\infty=0$ (since $L(R)=\sup_{|y|\ge R}|Y(0,y)|$ then obeys $L(R)\le CR^{-\beta}L(R)$ for large $R$, vanishing on a slice tail and hence on the product tail by Killing transport).

Suppose first that a Killing field commuting with $K$ has $A_\infty=0$ and a limiting translation $c_\infty$ with nonzero spatial projection $c\in\R^3\setminus\{0\}$. Its projection $b$ to the orbit space preserves the invariants $u$, $q$ and $\dd\alpha$ because the spacetime flow preserves $K$, its norm $-u^2$, and the normalized connection $-u^{-2}\pg(K,\cdot)$. With $\hat c=c/|c|$, choose $R_0$ large enough that $|b-c|\le|c|/2$ on $|y|\ge R_0$, so $|b|\le2|c|$ and $\hat c\cdot b\ge|c|/2$ there. From any point with $|y|>6R_0$, follow the forward flow of $b$ if $y\cdot\hat c\ge0$ and of $-b$ if $y\cdot\hat c<0$: before reaching $|y\cdot\hat c|\ge R_0$ the trajectory travels Euclidean length at most $4R_0$, so it stays in $|y|>2R_0$ and never meets $|y|=R_0$, after which $|y\cdot\hat c|$ increases at rate at least $|c|/2$ to infinity. Along every such escaping orbit, the preserved scalars $u$, $|\Rm_q|_q$ and $|\dd\alpha|_q$ must equal their limits $1,0,0$ at infinity, making the tail flat, contrary to hypothesis.

Now let $Y$ be an arbitrary Killing field on a tail and set $B=[K,Y]$. Because $K=\rd_t$ has $\rd K=0$, one has $B=\rd_t Y=A_\infty e_0+O(R^{-\beta})=O(1)$. Since $B$ is itself a Killing field, it has its own asymptotic Lorentz-skew generator $A'_\infty$; comparing $B=A'_\infty(0,y)+O(R^{1-\beta})$ with $B=O(1)$ forces $A'_\infty(0,y)=0$ for all $y\in\R^3$, which by Lorentz skewness of $A'_\infty$ gives $A'_\infty=0$. Applying the same estimate to the Killing field $B_2=[K,B]$ shows that its leading constant term is $A'_\infty e_0=0$, so $B_2=O(R^{-\beta})$ has zero Lorentz generator and zero translation limit, hence $B_2\equiv0$. Thus $B$ commutes with $K$ and has $A'_\infty=0$ with purely spatial limiting translation $A_\infty e_0$; by the spatial escape paragraph, $A_\infty e_0=0$ and $B\equiv0$. Hence $[K,Y]=0$ and $A_\infty$ is a purely spatial rotation generator. If $Y$ is timelike on a full tail, that spatial rotation generator must vanish (otherwise $A_\infty(0,y)$ is spacelike of length $\propto R$ along equatorial rays), leaving a commuting translation whose spatial part vanishes by the escape argument, so $Y$ is a constant multiple of $K$.
\end{proof}

Since every marked analytic end is stationary-isometric, up to a change of time section, to a constructed end obeying~\eqref{eq:falloff}, Lemma~\ref{lem:Killing} applies to every nonflat analytic end: an orientation- and time-orientation-preserving spacetime isometry between full tails must carry the normalized future Killing field of the first end to that of the second (the unique future-timelike Killing field on tails of unit limiting norm), reducing unmarked equivalence to marked equivalence on centered lists modulo $SO(3)$. On a flat tail, $\nabla K$ is parallel because $\Rm=0$ and tends to zero at infinity by~\eqref{eq:falloff}, so $\nabla K\equiv0$ and $(M_n,J_n)=(0,0)$. Dropping the time and space orientations lets a time sign $\varepsilon_t\in\{\pm1\}$ and orthogonal transformation $O\in O(3)$ act on centered lists by $M_n\mapsto O^*M_n$ and $J_n\mapsto\varepsilon_t(\det O)O^*J_n$. This completes the proof of Theorem~\ref{thm:moments}.

\section{Regularity across the point from radial entry}\label{sec:regular}

We now assume only the smooth exterior radial entry hypotheses~\eqref{eq:entry} of Theorem~\ref{thm:completion}, which invert under $x=y/R^2$ to~\eqref{eq:radial} on a punctured ball $0<r<r_0$.

\begin{lemma}\label{lem:rem}
If $(g,U)$ satisfies~\eqref{eq:radial} and the radial Einstein--Ernst equations~\eqref{eq:metric}--\eqref{eq:potential} on the punctured ball, then $(g,U)$ extends across $x=0$ to $C^{2,1/2}$ on a neighborhood of the origin, with $g(0)=I$, $\rd g(0)=0$ and $W=O_4(r^2)$ on the punctured ball.
\end{lemma}

\begin{proof}
In the notation of~\eqref{eq:radialT}--\eqref{eq:KT}, $U=O_5(1)$ and $g-I=O_5(r^{3/2})$ give $H=O_4(r^{-2})$ (since $s\,v\otimes v=O_4(1)$), and because $\K$ is homogeneous of degree two in $x$, every term of $\K(H)$ is $O_4(1)$, giving $\K(T)=O_4(r^2)$ while $Wg^{-1}W=O_4(r^3)$. Thus $(E-1)W=F_W=O_4(r^2)$ on the punctured ball. Since $W=O(r^{3/2})=o(r)$, no homogeneous degree-one mode can appear in $W$, so $W(x)=\int_0^1 t^{-2}F_W(tx)\,\dd t$ and $g(x)-I=\int_0^1 W(tx)\,\dd t/t$. Both radial kernels have finite weighted mass ($1$ and $1/2$, respectively) on $O_4(r^2)$, giving $W,g-I=O_4(r^2)$.

Write the potential equation~\eqref{eq:potential} on the punctured ball as $\Delta_\delta U=f$, where $f=(2\tau-\Sigma/(2s))U+(\Delta_\delta-\Delta_g)U$. Because $g^{-1}-I=O_4(r^2)$ multiplies $\rd^2 U=O_3(r^{-2})$ and the Christoffel symbols $\Gamma=O_3(r)$ multiply $\rd U=O_4(r^{-1})$, one has $f=O_3(1)$ on the punctured ball. Testing against $\psi\in C_c^\infty$ across a shrinking sphere $r=\varepsilon$ produces boundary fluxes $O(\varepsilon^2\|U\|_\infty+\varepsilon^2\|\rd U\|_{L^\infty(r=\varepsilon)})=O(\varepsilon)\to0$, so $\Delta_\delta U=f\in L^\infty$ holds distributionally across $x=0$. Interior $W^{2,p}$ estimates with $p>6$ yield $U\in C^{1,1/2}$ across $0$; setting $U_0=U(0)$, $|U(x)-U_0|=O(r)$ and scaled Schauder/elliptic estimates on dyadic punctured annuli give $U-U_0=O_4(r)$. Putting $p_0=U_0\cdot U_0$ and substituting back into~\eqref{eq:KT} and~\eqref{eq:metric} gives
\[
 \begin{aligned}
 W&=-2p_0(r^2 I-xx^t)+O_3(r^3),&
 g&=I-p_0(r^2 I-xx^t)+O_3(r^3),\\
 \tau&=2p_0+O_2(r),&
 \Sigma/s&=-4p_0+O_2(r).
 \end{aligned}
\]
Now $(g^{-1}-I)\rd^2 U=O_3(r^2)\cdot O_2(r^{-1})=O_2(r)$ and $\Gamma\,\rd U=O_2(r)\cdot O_3(1)=O_2(r)$, so $f=6p_0 U_0+O_1(r)$ (matching $\Delta_\delta[m/(1-m^2r^2)]|_{r=0}=6m^3$ on Schwarzschild, and vanishing at $0$ when $U_0=0$). Because $\rd f=O(1)$ is bounded on the punctured three-ball and the punctured ball in $\R^3$ is quasiconvex, $f$ extends to a Lipschitz function across $x=0$. Interior Schauder regularity gives $U\in C^{2,1/2}$, and the expansion of $g$ (or integration of $W\in C^{2,1/2}$ vanishing quadratically) gives $g\in C^{2,1/2}$ with $g(0)=I$ and $\rd g(0)=0$.
\end{proof}

Applying the dilation~\eqref{eq:dilate}, Lemma~\ref{lem:rem} makes $\|g_\epsilon-I\|_{C^{2,1/2}(B_1)}$ and $\|U_\epsilon\|_{C^{2,1/2}(B_1)}$ arbitrarily small as $\epsilon\downarrow0$. Taking $X_j=C^{j,1/2}(\overline B_1)$ ($j=0,1,2$) in Lemma~\ref{lem:common}, let us check that the factored metric solution $g_1$ of~\eqref{eq:factored} coincides with the physical rescaled metric $g_2=g_\epsilon$ for the same $U_\epsilon$: both $W_1,W_2$ vanish to second order at $0$ and have small $C^0$ norm, and in the weighted norm $N=\sup_{0<|x|\le1}|W_1(x)-W_2(x)|/r^2$ one has $|g_1(x)-g_2(x)|\le\half N r^2$, while subtracting~\eqref{eq:metric} for the two metrics gives $|(E-1)(W_1-W_2)|\le C(\delta^2+\|W_1\|_\infty+\|W_2\|_\infty)Nr^2$; applying $(E-1)^{-1}$ (which has weight-$r^2$ mass $\int_0^1 t^{-2}t^2\,\dd t=1$) yields $N\le\half N$ for small $\epsilon$, so $W_1=W_2$. Hence~\eqref{eq:nonlinear} holds everywhere on $\overline B_1$ with the factored $\mathcal F(U_\epsilon)$.

\section{The Dirichlet contraction and analytic completion}\label{sec:analytic}

Because $\mathcal F(U)$ contains the nonlocal radial integrals $(E+c)^{-1}$ from $0$ to $x$, standard local elliptic analyticity theorems do not apply off the shelf. Instead we run a Morrey--Nirenberg nested-ball contraction directly on the Dirichlet problem for~\eqref{eq:nonlinear}.

Fix $\mu=1/2$. Write $\mathcal P(f,b)$ for the solution of $\Delta_\delta v=f$ on $B_1$ with $v|_{\rd B_1}=b$. By global Schauder estimates and Lemma~\ref{lem:common} on $C^{j,\mu}(\overline B_1)$, there is a small radius $\delta_{\mathrm{uniq}}>0$ such that whenever $\|b\|_{C^{2,\mu}(\rd B_1)}$ is sufficiently small, $U\mapsto\mathcal P(\mathcal F(U),b)$ is a strict contraction on $\|U\|_{C^{2,\mu}(\overline B_1)}\le\delta_{\mathrm{uniq}}$. For small $\epsilon$, $U_\epsilon$ equals this unique $C^{2,\mu}$ fixed point for its own boundary trace $b_\epsilon=U_\epsilon|_{\rd B_1}$.

Now introduce, for $j\in\{0,1,2\}$ and a large parameter $D\ge1$ to be chosen solely in terms of Schauder constants, the spaces $X_j(D)$ of smooth functions on $B_1$ belonging to $C^{j,\mu}(\overline B_1)$ with finite norm
\[
 \|v\|_{j,D}=\sup_{\half\le\rho<1,\;n\ge0}
  \frac{(n+1)^2(1-\rho)^n}{D^n n!}\,M_{n,j}(v,\rho),\qquad
 M_{n,j}(v,\rho)=\max_{|\beta|=n}\|\rd^\beta v\|_{C^{j,\mu}(\overline B_\rho)}.
\]
Completeness follows from uniform convergence of all derivatives on compact balls together with the $n=0$ bound $\|v\|_{C^{j,\mu}(\overline B_1)}\le\|v\|_{j,D}$. Crucially, the algebra product constant of $X_j(D)$ is independent of $D\ge1$: by Leibniz's rule $\rd^\beta(uv)=\sum_{\gamma\le\beta}\binom{\beta}{\gamma}\rd^\gamma u\,\rd^{\beta-\gamma}v$ and Vandermonde's identity $\sum_{|\gamma|=k,\gamma\le\beta}\binom{\beta}{\gamma}=\binom{n}{k}$, the factors $D^k D^{n-k}=D^n$, $k!(n-k)!\binom{n}{k}=n!$ and $(1-\rho)^k(1-\rho)^{n-k}=(1-\rho)^n$ match the output weight identically, leaving only $c_j(n+1)^2\sum_{k=0}^n(k+1)^{-2}(n-k+1)^{-2}\le C_j$. Likewise, for $D\ge1$ the coordinate functions have norm bounded independently of $D$, $\rd_a:X_j(D)\to X_{j-1}(D)$ has norm at most $1$, and radial averages $(E+c)^{-1}$ ($c=1,2$) have norm at most $1$ because $\overline B_\rho$ is star-shaped ($t\overline B_\rho\subset\overline B_\rho$ for $0\le t\le1$). Thus Lemma~\ref{lem:common} holds on $X_2(D)\subset X_1(D)\subset X_0(D)$ with constants completely independent of $D\ge1$; moreover, since $\|\cdot\|_{C^{1,\mu}(\overline B_1)}\le\|\cdot\|_{1,D}$, for any $U\in X_2(D)$ with $\|U\|_{2,D}\le\delta$ small, its factored pair $(A,z)\in X_1(D)$ lies in the $C^{1,\mu}$ contraction ball and therefore coincides with the $C^{1,\mu}$ factored pair, so the two operators $\mathcal F$ agree on $X_2(D)$.

To bound $\mathcal P(f,b)$ in $X_2(D)$ using only the ordinary boundary norm $\|b\|_{C^{2,\mu}(\rd B_1)}$, let $n\ge1$, $\rho\in[\half,1)$, $h=(1-\rho)/(2n+2)$, and $w=\rd^\beta v$ with $|\beta|=n$. On any ball $B(x_0,h)$ centered at $x_0\in\overline B_\rho$ (so $B(x_0,h)\subset\overline B_{\rho+h}$), subtracting the affine Taylor polynomial of $w$ at $x_0$ bounds the oscillation of $w-\text{aff}$ by $Ch^{1+\mu}[Dw]_{\mu,B_{\rho+h}}$, while the divergence theorem on $B(x_0,h)$ bounds the mean of $\Delta_\delta w=\operatorname{div}(\nabla w-\nabla w(x_0))$ by $Ch^{\mu-1}[Dw]_{\mu,B_{\rho+h}}$ and its oscillation costs $Ch^\mu[\Delta_\delta w]_{\mu,B_{\rho+h}}$. Scaled interior Schauder estimates on $B(x_0,h/2)$ therefore bound both $[D^2 w]_\mu$ and $h^{-\mu}\sup|D^2 w|$ (controlling separated pairs as well) by $C(h^{-1}[Dw]_{\mu,B_{\rho+h}}+[\Delta_\delta w]_{\mu,B_{\rho+h}})$, while lower norms of $w$ are already controlled by $M_{n-1,2}(v,\rho+h)$. Hence
\[
 M_{n,2}(v,\rho)\le C\big(M_{n,0}(\Delta_\delta v,\rho+h)+h^{-1}M_{n-1,2}(v,\rho+h)\big).
\]
Since $[(1-\rho)/(1-\rho-h)]^n=[1+1/(2n+1)]^n\le\sqrt e$ and the $(n-1)$-term carries weight ratio $[2(n+1)^3/(D n^3)][(1-\rho)/(1-\rho-h)]^{n-1}\le 16\sqrt e/D$, truncating the supremum over $0\le n\le N$ as $A_N(v)$, global boundary Schauder at $n=0$ and induction on $N$ via the displayed interior bound show that $A_N(v)<\infty$ whenever $v=\mathcal P(f,b)$ with $f\in X_0(D)$ and $b\in C^{2,\mu}(\rd B_1)$, and yield
\[
 A_N(v)\le C_0\big(\|b\|_{C^{2,\mu}(\rd B_1)}+\|\Delta_\delta v\|_{0,D}\big)+\frac{C'}{D}A_{N-1}(v).
\]
Fix $D=2C'+1$, pass to $N\to\infty$ to obtain $\|\mathcal P(f,b)\|_{2,D}\le 2C_0(\|b\|_{C^{2,\mu}}+\|f\|_{0,D})$, then choose $\delta\le\delta_{\mathrm{uniq}}$ small enough (using the $D$-independent constants of Lemma~\ref{lem:common}) that $U\mapsto\mathcal P(\mathcal F(U),b)$ contracts $\|U\|_{2,D}\le\delta$ whenever $\|b\|_{C^{2,\mu}}$ is small. Finally, dilate the physical fields $(g_\epsilon,U_\epsilon)$ once more until $\|b_\epsilon\|_{C^{2,\mu}}$ satisfies this threshold and $\|U_\epsilon\|_{C^{2,\mu}}\le\delta_{\mathrm{uniq}}$. Iterating in $X_2(D)$ from $U^{(0)}=\mathcal P(0,b_\epsilon)\in X_2(D)$ (so $\mathcal F(U^{(k)})\in X_0(D)$ at every step by Lemma~\ref{lem:common}) produces a fixed point in $X_2(D)$ that lies in the $C^{2,\mu}$ uniqueness ball and therefore equals $U_\epsilon$. Uniform factorial bounds on $\overline B_{1/2}$ make the Taylor series of $U_\epsilon$, and of $(A,z,g_\epsilon)$ via~\eqref{eq:factored}, converge real-analytically on a neighborhood of $x=0$.

If instead one starts from a Cartesian chart $Y$ with $\gamma-I=O_7(\varrho^{-3/2})$ and $Z=O_7(\varrho^{-1})$ ($\varrho=|Y|$), so $\Gamma=O_6(\varrho^{-5/2})$, we construct unit-speed outgoing $\gamma$-geodesics $Y(R,n)=Rn+w(R,n)$ ($n\in\sph$) by solving
\begin{equation}
 w(R,n)=-\int_R^\infty(s-R)\Gamma(sn+w(s,n))\big(n+\rd_s w(s,n),\,n+\rd_s w(s,n)\big)\,\dd s .
 \label{eq:straighten}
\end{equation}
For large $R_0$,~\eqref{eq:straighten} contracts a closed ball (of radius proportional to the decay constant of $\Gamma$) in $\sup_{R\ge R_0,n\in\sph}(R^{1/2}|w|+R^{3/2}|\rd_R w|)$ with Lipschitz factor $O(R_0^{-3/2})$; differentiating~\eqref{eq:straighten} inductively in angle up to order $6$ solves the invertible linearized integral equation using derivatives of $\Gamma$ through order $6$, giving $\rd_n^\beta w=O(R^{-1/2})$ and $\rd_R\rd_n^\beta w=O(R^{-3/2})$ for $|\beta|\le6$, and the ODE $\rd_R^2 w=-\Gamma(Rn+w)(n+\rd_R w)^2$ supplies the remaining radial derivatives so that $Y(y)-y=w(R,y/R)=O_6(R^{-1/2})$ in $y=Rn$. For large $R_*$, restricting to the preimage of $\{|Y|\ge R_*\}$ gives a proper local diffeomorphism of the single connected exterior end onto a simply connected exterior, hence a global $C^6$ diffeomorphism under which $DY-I=O_5(R^{-3/2})$, the pulled-back metric satisfies $\tilde\gamma-I=O_5(R^{-3/2})$, and $Z\circ Y=O_5(R^{-1})$. Along each ray $n$, geodesic speed $|\rd_R Y|_\gamma^2$ is constant and tends to $1$ as $R\to\infty$, while $\rd_R[\gamma(\rd_R Y,\rd_A Y)]=\half\rd_A|\rd_R Y|_\gamma^2=0$ and $\gamma(\rd_R Y,\rd_A Y)=(n+O(R^{-3/2}))^t(I+O(R^{-3/2}))(R\rd_A n+O(R^{-1/2}))=O(R^{-1/2})\to0$ (since $n\cdot\rd_A n=0$) force $\tilde\gamma n=n$, establishing~\eqref{eq:entry}. Once $(g,U)$ is analytic across $x=0$, away from $x=0$ the inverted chart is a $C^2$ local isometry between smooth Riemannian metrics $\gamma$ and $r^{-4}g$, hence $C^\infty$ by expressing its second derivatives through the transformation of Christoffel symbols. Together with Lemma~\ref{lem:comparison}, this completes the proof of Theorem~\ref{thm:completion}.

\section{Physical completeness and the entry chart}\label{sec:entry}

\subsection{Equivalence of rest-space and conformal completeness}\label{sec:entryequiv}

We first prove Theorem~\ref{thm:completeness}(a) on an arbitrary connected three-manifold $\mathcal M$ with compact smooth boundary. A metric on $\mathcal M$ is complete toward infinity if and only if the boundaryless double $\widehat{\mathcal M}$ obtained by modifying a compact boundary collar and doubling $\mathcal M$ across $\rd\mathcal M$ is complete.

\begin{lemma}\label{lem:index}
Let $\gamma$ be a smooth Riemannian metric on a connected three-manifold $\mathcal M$ with compact smooth boundary, and suppose that outside a compact set a smooth function $l$ satisfies
\begin{equation}
 \Ric_\gamma\ge 2\,\dd l\otimes\dd l .
 \label{eq:riclower}
\end{equation}
If $\gamma$ is incomplete toward infinity, there exists a unit-speed $\gamma$-geodesic escaping all compact subsets of $\mathcal M$ on a finite terminal interval, along which, in remaining $\gamma$-arclength $x\in(0,x_0]$,
\begin{equation}
 |l(b)-l(a)|\le\half\log(b/a)+3\qquad(0<a\le b\le x_0/2).
 \label{eq:logbound}
\end{equation}
In particular, that escaping path has finite length in $e^{-2pl}\gamma$ for every $|p|<2$.
\end{lemma}

\begin{proof}
In a compact normal collar of the boundary, interpolate $\gamma=\dd t^2+h_t$ smoothly to $\dd t^2+h_0$ near $t=0$. This leaves incompleteness toward infinity and \eqref{eq:riclower} on the tail unchanged. Double across the product collar to obtain a smooth boundaryless manifold $\widehat{\mathcal M}$, keeping the notation $\gamma$ for its metric. If the boundary is empty, take $\widehat{\mathcal M}=\mathcal M$. Fix a basepoint $o$ and let $S$ be the supremum of radii $s>0$ for which the closed $\gamma$-ball $\overline B_\gamma(o,s)$ is compact; incompleteness and local compactness give $0<S<\infty$. By local Hopf--Rinow, every point at distance $<S$ is joined to $o$ by a minimizing unit-speed geodesic. For $j\ge1$, choose points in the noncompact ball $\overline B_\gamma(o,S+1/j)$ outside the $j$-th member of a compact exhaustion and truncate paths of length $<S+2/j$ slightly before length $S$ to obtain endpoints $p_j\in B_\gamma(o,S)$ with $d_\gamma(o,p_j)\uparrow S$ and no convergent subsequence. Passing to a convergent subsequence of initial unit directions of minimizers from $o$ to $p_j$ produces a unit-speed geodesic $c:[0,S)\to\widehat{\mathcal M}$ that minimizes on every $[0,s]$ ($s<S$) and escapes every compact set as $t\uparrow S$ (since an accumulation point would extend $c$ past $S$ and force $p_j$ to converge), hence eventually stays in one copy of the vacuum tail of $\mathcal M$.

Parametrize a terminal vacuum segment by remaining $\gamma$-length $x=S-t\in(0,x_0]$. Summing the second variation of arclength along two parallel $\gamma$-orthonormal normal fields multiplied by a compactly supported piecewise smooth function $f$ on $(0,x_0]$ with $f(x_0)=0$ and using~\eqref{eq:riclower} gives
\[
 \int_0^{x_0}f(x)^2(l'(x))^2\,\dd x
 \le\half\int_0^{x_0}f(x)^2\Ric_\gamma(\dot c,\dot c)\,\dd x
 \le\int_0^{x_0}(f'(x))^2\,\dd x .
\]
For $0<a\le b\le x_0/2$, choose $f(x)=\sqrt x$ on $[a,b]$, rising linearly from $0$ on $[a/2,a]$ and falling linearly to $0$ on $[b,2b]$. The two linear ramps contribute Dirichlet energies $(a/2)(2/\sqrt a)^2=2$ and $b(1/\sqrt b)^2=1$, while $\int_a^b[(\sqrt x)']^2\,\dd x=\frac14\log(b/a)$. With $A=\log(b/a)\ge0$, Cauchy--Schwarz gives
\[
 |l(b)-l(a)|
 \le\left(\int_a^b x(l')^2\,\dd x\right)^{1/2}\left(\int_a^b\frac{\dd x}{x}\right)^{1/2}
 \le\sqrt{A(A/4+3)}\le\frac{A}{2}+3 ,
\]
proving~\eqref{eq:logbound}. Fixing $b=x_0/2$ bounds $e^{-pl(x)}\le C x^{-|p|/2}$, which is integrable on $(0,b]$ whenever $|p|<2$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:completeness}\textup{(a)}]
Set $l=\log u$, so $V=e^{2l}$ and $u^{-2p}\gamma=e^{-2pl}\gamma$ (with $q=u^{-2}\gamma$ at $p=1$). Even without global simple connectivity, $\dd(V^2*_\gamma\dd\alpha)=0$ supplies a local twist potential $\omega$ with $\dd\omega=-V^2*_\gamma\dd\alpha$, so~\eqref{eq:ernstric} holds everywhere in the vacuum region and gives $\Ric_\gamma=2\,\dd l\otimes\dd l+(2V^2)^{-1}\dd\omega\otimes\dd\omega\ge2\,\dd l\otimes\dd l$. By Lemma~\ref{lem:index}, completeness of $u^{-2p}\gamma$ toward infinity for any one $|p|<2$ (in particular $q$-completeness at $p=1$) implies $\gamma$-completeness toward infinity.

Conversely, assume $\gamma$ is complete toward infinity. Fix a compact smooth reference hypersurface $\Sigma_0\subset\mathcal M$ ($\Sigma_0=\rd\mathcal M$ when $\rd\mathcal M\ne\emptyset$, or the boundary of a small ball when $\rd\mathcal M=\emptyset$) and let $d=d_\gamma(\Sigma_0,\cdot)$. Locally $\Phi=(V,\omega)$ is a harmonic map into the hyperbolic plane $(\dd V^2+\dd\omega^2)/(2V^2)$ of constant curvature $-2$, with energy density $e=|\dd\Phi|_\gamma^2=\Scal_\gamma$ defined globally. The harmonic-map Bochner identity and $|\Ric_\gamma|^2\ge\frac13\Scal_\gamma^2$ give
\begin{equation}
 \Delta_\gamma e\ge 2|\Ric_\gamma|_\gamma^2\ge\tfrac23 e^2 .
 \label{eq:bochner0}
\end{equation}
On the ball $B_\gamma(y,a)$ of radius $a=d(y)/2$ around $y$, put $H=a^2-s^2$ where $s=d_\gamma(y,\cdot)$. At a positive maximum $x$ of $H^2e$ we use Laplacian comparison $\Delta_\gamma s^2\le6$ for $\Ric_\gamma\ge0$. If $x$ lies in the cut locus of $y$, move $y$ a distance $\varepsilon$ toward $x$ along a minimizing segment and use the smooth upper support $s_\varepsilon=\varepsilon+d_\gamma(y_\varepsilon,\cdot)$ near $x$. Replacing $s$ by $s_\varepsilon$ preserves the local maximum and gives $\Delta_\gamma s_\varepsilon^2(x)\le 2+4s(x)/(s(x)-\varepsilon)$. Elsewhere take $s_\varepsilon=s$. Applying the maximum principle to $H_\varepsilon^2e$ with $H_\varepsilon=a^2-s_\varepsilon^2$ and $|\dd H_\varepsilon|_\gamma\le2a$ at $x$ gives
\[
 \tfrac23 e\le \limsup_{\varepsilon\downarrow0}\left(-\frac{2\Delta_\gamma H_\varepsilon}{H}+\frac{6|\dd H_\varepsilon|_\gamma^2}{H^2}\right)
 \le\frac{12}{H}+\frac{24a^2}{H^2}\le\frac{36a^2}{H^2},
\]
whence $e(y)\le 54/a^2=216/d(y)^2$ and $|\dd l|_\gamma\le C/d$. For any $y$ with $d(y)>2$, join $\Sigma_0$ to $y$ by a $\gamma$-minimizer of length $d(y)$; applying the ramp test of Lemma~\ref{lem:index} on $[1,d(y)/2]$ (in arclength measured from $\Sigma_0$) along this minimizer and integrating $|\dd l|_\gamma\le C/d$ on $[d(y)/2,d(y)]$ gives
\begin{equation}
 c_0(1+d)^{-1/2}\le u\le C_0(1+d)^{1/2}
 \label{eq:ugrowth}
\end{equation}
for positive constants $c_0,C_0$ depending on the end. Because $\{d\le R\}$ is compact by completeness and $|\dd d|_\gamma\le1$, every curve escaping all compact sets has $d\to\infty$; integrating $(1+d)^{-1}$ along it shows that $u^{-2p}\gamma$ is complete toward infinity for every $|p|\le2$ (including $|p|=2$ in this direction).

Finally, along any affine spacetime geodesic $X(\tau)=(t(\tau),y(\tau))$ not meeting $\rd\mathcal M$, the conserved quantities $P_t=u^2(\dot t+\alpha(\dot y))$ and $\epsilon_0=\pg(\dot X,\dot X)$ satisfy $|\dot y|_\gamma^2=P_t^2+\epsilon_0 u^2\le C_X(1+d)$ by~\eqref{eq:ugrowth}, so $d(y(\tau))$ stays bounded on finite affine intervals, confining $y(\tau)$ to a compact set where $|\dot y|_\gamma$ and $|\dot t|$ remain bounded; hence $X$ extends indefinitely unless it meets $\rd\mathcal M$. Conversely, if $q$ is incomplete toward infinity, a terminal segment avoiding $\rd\mathcal M$ of the escaping finite-length $q$-minimizer supplied by the first paragraph of Lemma~\ref{lem:index} lifts horizontally via $\dot t=-\alpha(\dot y)$ to an incomplete escaping spacelike spacetime geodesic (since $-u^2(\dot t+\alpha(\dot y))^2$ is quadratic in $\dot t+\alpha(\dot y)$, horizontal lifts of $q$-geodesics are spacetime geodesics).

To verify sharpness at $|p|=2$, take the Schwarzschild end~\eqref{eq:schwarz} on $R\in(|m|,R_1]$ and treat $R\downarrow|m|$ as the escaping end: its $\gamma$-length $\int_{|m|}^{R_1}\dd R$ is finite, whereas $u\asymp(R-|m|)^{1/2}$ for $m>0$ makes $u^{-2p}\gamma$ complete toward $R\downarrow|m|$ for all $p\ge2$, and $u\asymp(R-|m|)^{-1/2}$ for $m<0$ makes $u^{-2p}\gamma$ complete for all $p\le-2$.
\end{proof}

\subsection{From conformal completeness to the radial entry chart}\label{sec:entrychart}

We now assume $\mathcal M=\R^3\setminus\mathring B$ and $\gamma$ complete toward infinity, and prove Theorem~\ref{thm:completeness}(b) and Corollary~\ref{cor:full}.

\paragraph{Curvature derivative decay and Euclidean annuli.}
Fill the inner boundary smoothly to obtain a complete metric (still denoted $\gamma$ outside the filling) on $\R^3$, fix a basepoint $o$ in the filling, and put $r_{\mathrm f}=\dist(o,\cdot)$, which differs from $d=d_\gamma(\rd\mathcal M,\cdot)$ by a bounded constant. Outside a compact ball $B(o,r_0)$ enclosing the filling, $\Ric_\gamma\ge0$ and $|\Rm_\gamma|_\gamma\le C r_{\mathrm f}^{-2}$ by three-dimensional curvature algebra and $e\le 216/d^2$. Rescaling any ball $B(p,r_{\mathrm f}(p)/4)$ to unit radius gives $\mathcal E_0=|\dd\Phi|^2\le C_0$. Commuting covariant derivatives with the harmonic-map tension equation into the constant-curvature hyperbolic target---whose target Riemann tensor is parallel and whose domain Riemann tensor is a quadratic algebraic expression in $\dd\Phi$---shows inductively that $\mathcal E_j=|\nabla^j\dd\Phi|^2$ satisfies, in rescaled units,
\begin{equation}
 \Delta\mathcal E_j\ge 2\mathcal E_{j+1}-C_j(1+\mathcal E_j)\qquad(j\ge0),
 \label{eq:higherboch}
\end{equation}
where the case $j=0$ follows directly from the harmonic-map Bochner formula and the bound on $\mathcal E_0$. For $j\ge1$ every commutator product has total derivative order $j$ and hence at most one factor of order $j$. Because scaling invariance transfers any point bound $r_{\mathrm f}^{2+2m}\mathcal E_m\le C'_m$ across every ball $B(p,r_{\mathrm f}(p)/4)$, $\mathcal E_0,\ldots,\mathcal E_{j-1}$ are already uniformly bounded on the unit rescaled ball around $p$ at step $j$. Choose a smooth radial cutoff $\chi(\rho)$ of rescaled distance $\rho$ to $p$ with $\chi\equiv1$ on $[0,1/2]$, $\chi\equiv0$ past $3/4$ and $\chi'\le0$. At a maximum of $F_j=\chi(\rho)^2\mathcal E_j+A\mathcal E_{j-1}$, replacing $\rho$ at a cut point by a Calabi upper support $\rho_\varepsilon\ge\rho$ satisfies $\chi(\rho_\varepsilon)\le\chi(\rho)$ (since $\chi'\le0$) and therefore supports $F_j$ from below, while $\Delta\rho\le 2/\rho$ gives $\chi'(\rho)\Delta\rho\ge 2\chi'(\rho)/\rho$ bounded below away from $\rho=0$ where $\chi'\equiv0$. Using $|\dd\mathcal E_j|\le 2\sqrt{\mathcal E_j\mathcal E_{j+1}}$ to absorb the cutoff cross term $4\chi|\dd\chi||\dd\mathcal E_j|\le\chi^2\mathcal E_{j+1}+C\mathcal E_j$ and choosing $A$ large bounds $\mathcal E_j$ on the half-ball without requiring any lower bound on the injectivity radius. Returning to physical units yields
\begin{equation}
 \Ric_\gamma\ge0,\qquad |\nabla^j\Rm_\gamma|_\gamma\le C_j r_{\mathrm f}^{-2-j}\quad(j\ge0)
 \qquad\text{outside }B(o,r_0).
 \label{eq:curvdecay}
\end{equation}

Theorem~\ref{thm:cubic} in Appendix~\ref{app:cubic} now gives positive cubic volume growth $\lim_{R\to\infty}R^{-3}|B(o,R)|=v_\infty>0$, and Proposition~\ref{prop:annuli} produces a dyadic sequence of scales $S_j=2^j S_0$ and smooth embeddings $F_j:\{1/8\le|z|\le16\}\to\mathcal M$ whose coordinate maps $z_j=F_j^{-1}$ satisfy, for every integer $m\ge0$,
\[
 \|S_j^{-2}F_j^*\gamma-I\|_{C^m}+\|r_{\mathrm f}\circ F_j/S_j-|z|\|_{C^0}\longrightarrow0
 \qquad(j\to\infty),
\]
such that $\{1\le r_{\mathrm f}/S_j\le 2.5\}$ lies in the domain of $z_j$ and $\{1.5\le r_{\mathrm f}/S_j\le 2.5\}$ lies in the overlap of the domains of $z_j$ and $z_{j+1}$, without assuming connectedness of distance spheres.

\paragraph{Gluing into a single asymptotic chart.}
On the connected Euclidean shell $1.6<|z|<2.4$, the transition map $T_j(z)=2 z_{j+1}(F_j(z))$ is defined for all large $j$ and satisfies $(DT_j)^t DT_j=I+o(1)$; expressing $\rd^2 T_j$ through the difference of the two pulled-back Christoffel symbols gives $\rd^2 T_j=o_{C^m}(1)$ for every fixed $m\ge0$, and integrating along bounded paths on $1.65\le|z|\le2.35$ yields $T_j(z)=O_j z+c_j+o_{C^m}(1)$ for every fixed $m\ge0$ with $O_j\in O(3)$. Comparing $r_{\mathrm f}/S_j=|T_j(z)|+o(1)=|z|+o(1)$ at opposite points $\pm z$ gives $|O_j z\pm c_j|=|z|+o(1)$, forcing $c_j=o(1)$. After orienting and recursively aligning the orthogonal matrices $O_j$, the scaled coordinates $S_j z_j$ and $S_{j+1}z_{j+1}$ differ after division by $S_j$ by $o_{C^m}(1)$ for every fixed $m\ge0$ on $\{1.65\le|z_j|\le2.35\}$ (which for large $j$ contains a neighborhood of the cutoff support $7/4\le|z_j|\le9/4$ inside the overlap $\{1.5\le r_{\mathrm f}/S_j\le 2.5\}$). Define a single map $y$ on $\{r_{\mathrm f}\ge\frac54 S_{j_0}\}$ by setting $y=S_j z_j$ on the gaps $\frac54 S_j\le r_{\mathrm f}\le\frac32 S_j$ and interpolating $(1-\eta(|z_j|))S_j z_j+\eta(|z_j|)S_{j+1}z_{j+1}$ on the transition bands $\frac32 S_j<r_{\mathrm f}<\frac52 S_j=\frac54 S_{j+1}$, where $\eta\in C^\infty(\R)$ vanishes on $(-\infty,7/4]$ and equals $1$ on $[9/4,\infty)$. Because $|z_j|=r_{\mathrm f}/S_j+o(1)$ lies below $7/4$ near $r_{\mathrm f}=\frac32 S_j$ and above $9/4$ near $r_{\mathrm f}=\frac52 S_j$, $\eta(|z_j|)$ is constant on open neighborhoods of every seam, so $r_{\mathrm f}$ is never differentiated and $y$ is a smooth local diffeomorphism with $|y|/r_{\mathrm f}\to1$.

Restricting $y$ to the preimage of $\{|y|\ge D_*\}$ for large $D_*$ gives a proper local diffeomorphism by completeness at infinity and exclusion of the inner seam, hence a finite-sheeted covering map onto the simply connected exterior $\{|y|\ge D_*\}$. Because every connected component of the preimage reaches arbitrarily large $r_{\mathrm f}$ and $\mathcal M$ has one connected end, there is a single sheet, giving a global chart $y$ ($D=|y|$) in which $\gamma=I+o_m(1)$ for every integer $m\ge0$ (with one extra power of $D^{-1}$ per derivative from the dyadic scaling).

\paragraph{Lapse normalization and straightening to radial gauge.}
Denote hyperbolic target distance by $d_{\mathrm H}$. Since $|\dd\Phi|_\gamma^2=e=o(D^{-2})$ on the nearly flat spheres $\{D=T\}$, $\operatorname{diam}_{d_{\mathrm H}}\Phi(\{D=T\})\to0$ as $T\to\infty$. Fix any $\beta\in(1/2,1)$, say $\beta=3/4$: for large $D\ge D_0$, $\Delta_\gamma(D^{-\beta})=\beta(\beta-1)D^{-\beta-2}(1+o(1))<0$. Because $d_{\mathrm H}(\Phi(\cdot),p_T)$ is subharmonic (smoothed near coincidence by $(d_{\mathrm H}^2+\delta^2)^{1/2}$), maximum-principle comparison on $D_0\le D\le T$ for $p_T\in\Phi(\{D=T\})$ gives, at any $y_*$ with $D(y_*)=2D_0$,
\[
 d_{\mathrm H}(\Phi(y),p_T)\le o_T(1)+\big(C+d_{\mathrm H}(\Phi(y_*),p_T)\big)(D_0/D)^\beta .
\]
Evaluating at $y=y_*$ where $(D_0/D(y_*))^\beta=2^{-\beta}<1$ confines $p_T$ to a fixed compact hyperbolic ball, so $\Phi(y)\to(V_\infty,\omega_\infty)$ with $V_\infty>0$ at rate $O(D^{-\beta})$. Setting $a=V_\infty^{-1/2}>0$, the time-rescaling $t'=t/a$ ($K'=aK$, $\alpha'=\alpha/a$, $\gamma'=a^2\gamma$, $V'=a^2 V$, $\omega'=a^2(\omega-\omega_\infty)$, $y'=ay$, leaving $\pg$ unchanged) uniquely normalizes $V\to1$ and $\omega\to0$, with $Z=O_k(D^{-3/4})$ and hence $\Rm_\gamma=O_k(D^{-7/2})$ for every $k$ by scaled interior elliptic estimates on~\eqref{eq:orbit}.

Orthonormalize the coordinate frame on an inner sphere $D=D_1$ and parallel-transport it along coordinate rays: its radial connection matrix vanishes and its angular connection matrices satisfy $\rd_D B_A=\mathcal R_{DA}=O(D^{-5/2})$, converging at infinity to a connection on $\sph$ whose curvature is $O(D^{-3/2})$ at radius $D$ and therefore vanishes in the limit, so it trivializes globally on $\sph$. Rotating the frame by that angular trivialization gives $B=O_k(D^{-5/2})$ in Cartesian components, so the dual orthonormal coframe $\vartheta$ satisfies $\dd\vartheta=O_k(D^{-5/2})$. Setting $\eta_D=0$ and $\eta_A=-\int_D^\infty(\dd\vartheta)_{uA}\,\dd u$ (using $2\beta=3/2>1$ both for convergence and for $\lim_{u\to\infty}(\dd\vartheta)_{AB}=0$) gives $\dd\eta=\dd\vartheta$ with $\eta=O_k(D^{-3/2})$ in Cartesian components. Integrating the closed coframe $\vartheta-\eta=\dd Y_{\mathrm c}$ on the simply connected exterior produces a proper diffeomorphism $Y_{\mathrm c}$ onto a target exterior (since $\rd_D Y_{\mathrm c}=\vartheta(\rd_D)$ and parallel transport along coordinate rays gives $\rd_D(D\rd_D Y_{\mathrm c}-Y_{\mathrm c})=D\rd_D^2 Y_{\mathrm c}=D\vartheta(\nabla_{\rd_D}\rd_D)=o(1)$, whence $Y_{\mathrm c}/D-\rd_D Y_{\mathrm c}=o(1)$ by radial averaging and $|\rd_D Y_{\mathrm c}|\to1$) in which $\gamma=(\dd Y_{\mathrm c}+\eta)^t(\dd Y_{\mathrm c}+\eta)=I+O_k(D^{-3/2})$.

Relabeling $D=|Y_{\mathrm c}|$, one has $\Delta_\gamma(D^{-1}-D^{-2})=-2D^{-4}+O(D^{-9/2})<0$ far out; since $\lambda=e\ge0$, comparing $\pm Z_M$ and $\pm Z_J$ for $\Delta_\gamma-2\lambda$ against a multiple of $D^{-1}-D^{-2}$ yields $Z=O_k(D^{-1})$ for all $k$ after scaled interior estimates. Applying the outgoing geodesic straightening~\eqref{eq:straighten} of Section~\ref{sec:analytic} (differentiated in angle and radius to every fixed order $k$) then produces a smooth radial chart $y=Rn$ satisfying~\eqref{eq:entry} at every derivative order (and likewise around any rigid image $OY_{\mathrm c}+c$). Combining Theorems~\ref{thm:completeness}, \ref{thm:completion} and~\ref{thm:moments} yields Corollary~\ref{cor:full}.

\appendix
\section{Cubic volume growth and Euclidean rescaled annuli}\label{app:cubic}

In this appendix we give a self-contained proof of positive cubic volume growth and Euclidean rescaled annuli under the curvature-derivative decay~\eqref{eq:curvdecay} earned in Section~\ref{sec:entrychart}. We retain Reiris's overarching geometric ideas of cutting along small-area tori to obstruct collapse in $\R^3$ and passing from non-collapsed volume to flat annular cones~\cite{two,volume}, while replacing both external collapse/fibration theory and the step arguments of~\cite{two,volume} by elementary arguments using bounded-net circle maps, $SO(3)$ holonomy transport, a Lagrangian boundary relation, and normal-chart graph compactness.\footnote{Specifically, keeping the proof self-contained avoids the factor-of-four scale comparison $2^l r_m<2^{j_m+l+6}\hat r_0\Rightarrow 2^l r_m<\hat r_{j_m+l+5}/2$ after~(13) in~\cite{two} as well as four inferences in~\cite{volume} that require additional hypotheses or arguments: deducing intrinsic piece diameter bounds from fixed-depth ambient covering numbers alone (\cite[pp.~328--330]{volume}), choosing compatible Seifert fibrations across overlaps (\cite[p.~338]{volume}), bounding total piece diameter by interval length plus small fiber diameters as in eq.~(18) on~\cite[p.~347]{volume} (compare $4\,\dd x^2+\delta^2 g_{\mathrm{flat}}$ on $[0,1]\times\mathbb T^2$, whose diameter is at least $2$ for every $\delta>0$), and passing from an interval collapse limit to a torus-product cover without excluding singular endpoint fibers (\cite[p.~352]{volume}). None of these points is a counterexample to~\cite[Theorem~1.1]{volume}; here we assume all derivative bounds~\eqref{eq:curvdecay} and make no claim to the unsmoothed Riemannian theorem without them.}

\begin{theorem}[Cubic volume growth]\label{thm:cubic}
Let $(\R^3,g)$ be a complete smooth Riemannian three-manifold, fix $o\in\R^3$, put $r=\dist_g(o,\cdot)$, and suppose that outside a compact ball $B(o,r_0)$ one has
\begin{equation}
 \Ric_g\ge0,\qquad |\nabla^j\Rm_g|_g\le C_j r^{-2-j}\quad(j\ge0).
 \label{eq:appdecay}
\end{equation}
Then the shifted excess-volume ratio $(R-r_0)^{-3}\operatorname{Vol}_g(B(o,R)\setminus B(o,r_0))$ is nonincreasing on $(r_0,\infty)$, so the asymptotic volume ratio $v_\infty=\lim_{R\to\infty}R^{-3}\operatorname{Vol}_g B(o,R)$ exists and is strictly positive.
\end{theorem}

\begin{proof}
\emph{Step 1: Monotonicity, covering numbers and torus cuts.}
Along any minimizing unit-speed geodesic from $o$ parametrized by $t>r_0$ prior to its cut time, $d_g(o,\gamma(t))=t>r_0$, so the segment never re-enters $B(o,r_0)$ and $\Ric_g\ge0$ holds along it. By the traced Riccati/Jacobi equation, the square root $u(t)=J(t,\theta)^{1/2}$ of the polar area density is nonnegative and concave on $(r_0,t_{\mathrm{cut}}(\theta))$, so
\[
 \frac{u(t)}{t-r_0}=\frac{u(t)-u(r_0)}{t-r_0}+\frac{u(r_0)}{t-r_0}
\]
is nonincreasing (and remains nonincreasing when set to $0$ past $t_{\mathrm{cut}}(\theta)$). Squaring and integrating over $\theta\in\sph$ shows that $(R-r_0)^{-3}\operatorname{Vol}_g(B(o,R)\setminus B(o,r_0))$ is nonincreasing, so $v_\infty=\lim_{R\to\infty}R^{-3}\operatorname{Vol}_g B(o,R)\in[0,\infty)$ exists. Assume for contradiction that $v_\infty=0$.

First, every rescaled annulus $\{aR\le r\le bR\}$ ($0<a<b$, $R$ large) has uniformly bounded covering numbers at any fixed scale $\epsilon R$ ($\epsilon<a/10$). Fix a sphere $S_L=\rd B(o,L)$ with $L>r_0$ and cover $S_L$ by $N_p$ closed patches of diameter $<2(L-r_0)$. Assign each point of $\{aR\le r\le bR\}$ to the patches met by radial minimizers from $o$ to it; any minimizing geodesic between two points in the same patch group has length $<r(x)+r(y)-2L+2(L-r_0)=r(x)+r(y)-2r_0$ via the patch shortcut and therefore cannot enter $B(o,r_0)$, so $\Ric_g\ge0$ holds along it. Given any disjoint collection of $\epsilon R$-balls in $\{aR\le r\le bR\}$, assign each ball to a patch group occupying at least $1/N_p$ of its volume, pick a point $x_*$ of that group inside a least-volume ball $B_*$ of the group, and contract all assigned group subsets toward $x_*$ along minimizing segments by a fixed small factor $\lambda<\epsilon/[2(b+\epsilon)]$: polar Jacobian comparison retains at least $\lambda^3/N_p$ of each ball's volume inside $B(x_*,\epsilon R)\subset B(\text{center}(B_*),2\epsilon R)$, whose volume is at most $8\operatorname{Vol}_g(B_*)$ by local Bishop--Gromov doubling away from $B(o,r_0)$, bounding the disjoint ball count in each patch group by $8N_p/\lambda^3$ and the total count by $8N_p^2/\lambda^3$.

Set $R_k=10^k$ and rescale to $g_k=R_k^{-2}g$. On $0.8<r/R_k<1.5$, $|\nabla^j\Rm_{g_k}|\le C'_j$, so on tangent balls of a fixed small radius $r_1$ below the conjugate scale, $\exp_x$ is a local diffeomorphism onto a normal lift where the pulled-back metric has uniformly elliptic coefficients with uniformly bounded derivatives of all orders, and at nearby lifted centers the lifted exponential map is injective on a smaller fixed radius $r_2$. Smoothing $r/R_k$ by $\tilde r_k(x)=\int_{T_x}\rho(v)[r(\exp_x v)/R_k]\,\dd v$ against a radial bump supported in $|v|<\min(0.01,r_2)$ gives $|\tilde r_k-r/R_k|<0.01$ with uniformly bounded covariant derivatives of all orders (changing variables in the lifted chart to place derivatives on the kernel). Extracting a smooth limit on finitely many covering lifted balls if a sequence failed and applying Sard's theorem off the finite union of lifted critical-value sets supplies a level $t_k\in(1.1,1.2)$ with $|\nabla\tilde r_k|\ge c_0>0$ on a band $|\tilde r_k-t_k|\le\eta_0$ of uniform positive width.

Let $K_k$ be the closure of the connected component of $\{\tilde r_k\le t_k\}$ containing $o$ (and $B(o,R_k)$, lying inside $B(o,1.3R_k)$). Flowing by $\nabla\tilde r_k/|\nabla\tilde r_k|^2$ gives disjoint two-sided collars of uniform width around each component $T$ of $\rd K_k$, uniformly bilipschitz and $C^m$-bounded relative to product collars with the induced metric on $T$. Since $v_\infty=0$, collar volumes tend to zero, so $|T|_{g_k}\to0$. Because $|K_T|\le C$ by the Gauss equation and each component $T$ is compact and two-sided (hence orientable, $\chi(T)\in2\mathbb Z$) with $|\int_T K_T|<C|T|\to0<4\pi$, Gauss--Bonnet forces $\chi(T)=0$, so every cut component $T$ is a two-torus.

In $\R^3$ every embedded torus separates and $K_k$ is connected, so each component of $\R^3\setminus K_k$ meets a single boundary torus of $K_k$, with exactly one unbounded component. Define a \emph{piece} $U$ at scale $k$ as the closure of a component of $\R^3\setminus K_k$ intersected with $K_{k+1}$; following paths inside $K_{k+1}$ back to $K_k$ shows $U$ is connected with one incoming torus and zero or more outgoing tori, forming a tree with one infinite trunk and finite branches. Short ambient paths between points of $U$ (or of a single boundary torus $T$) retract into $U$ (or onto $T$) along the collars with bounded length distortion, so the ambient covering bound implies a uniform bound on the intrinsic diameters of $U$ and its boundary tori in $g_k$-units, as well as on the number $b\ge1$ of boundary tori of $U$.

\emph{Step 2: Null-homology short-loop obstruction on a compact side.}
Let $P\subset\R^3$ be the compact side away from $o$ of a cut torus $T$ in $g_k$-units (so $1\le r|_T\le1.3$, $r\ge1$ on $P$, and $A=|T|_{g_k}$). We prove that there exist universal thresholds $\varepsilon_{\mathrm{diam}},\ell_*>0$ such that if $\operatorname{diam}_T(T)<\varepsilon_{\mathrm{diam}}$, then every primitive closed curve $c\subset T$ whose class vanishes in $H_1(P;\mathbb Z)$ has $\operatorname{length}(c)\ge\ell_*$, with constants independent of $\max_P r$.

First, we establish $\int_P r^{-2}\le CA$. Choose $L\ge8(4+\max_P r)$ and put $h=4+\dist(\cdot,S_L)-L$ where $S_L=\rd B(o,L)$. Every path from $P$ to $S_L$ crosses $T$, giving $2.7+\dist(\cdot,T)\le h\le4+r$, so $h\asymp r$. For all sufficiently distant cuts $R_k$, every minimizing geodesic from $P$ to $S_L$ avoids $B(o,r_0)$: otherwise, in unscaled units, starting points $x_m\to\infty$ whose minimizers visit $B(o,r_0)$ have length at least $r(x_m)+L-2r_0$, whereas reversing a radial minimizer from $o$ to $x_m$ down to a fixed radius $b_{\mathrm f}>r_0$, joining by $o(1)$ to a subsequential limiting ray from $o$, and continuing along that ray to $S_L$ gives a path of length $r(x_m)+L-2b_{\mathrm f}+o(1)<r(x_m)+L-2r_0$. Upper support functions from nearest points of $S_L$ (shifted slightly inward at cut points) therefore make $h$ semiconcave on $P$ with $\Delta h\le 2/(L-\max_P r)\le 1/(2h)$ in the sense of Radon measures (its singular part being nonpositive), and $|\dd h|=1$ almost everywhere gives $-\Delta\log h\ge\half h^{-2}$ distributionally. Testing against a collar cutoff vanishing on $T$ and equal to $1$ past fixed collar depth (whose gradient integral is $\le CA$ while $|\dd\log h|\le1$) yields
\begin{equation}
 \int_P r^{-2}\,\dd V\le CA .
 \label{eq:V1}
\end{equation}

Adjoining $\infty$ to $\R^3$ to form $S^3$, Mayer--Vietoris gives $H_1(T;\mathbb Z)\cong H_1(P;\mathbb Z)\oplus H_1(P';\mathbb Z)\cong\mathbb Z^2$ with each inclusion surjective and $H_3(S^3)\xrightarrow{\sim}H_2(T)$, forcing $H_2(P)=0$; since $\chi(P)=\half\chi(T)=0$ and any direct summand of $\mathbb Z^2$ is free, $H_1(P;\mathbb Z)\cong\mathbb Z$. Solving the scalar Neumann problem represents an integral generator of $H^1(P;\mathbb Z)$ by a harmonic one-form $\theta$ ($\dd\theta=0$, $\dd^*\theta=0$) with $\theta(\nu)=0$ on $T$, where $\nu$ is the outward unit normal. Because $\Ric\ge0$ on $P$, $|\theta|^2$ is subharmonic and attains $M_\theta=\max_P|\theta|>0$ on $T$. Because $\nabla\theta$ is symmetric and trace-free in dimension three, $|(\nabla\theta)(e)|^2\le\frac23|\nabla\theta|^2$ on unit vectors, so $f_\delta=(|\theta|^2+\delta^2)^{1/2}$ satisfies $\Delta f_\delta\ge|\nabla\theta|^2/(3f_\delta)$ on $P$ and $\rd_\nu f_\delta=-\mathrm{II}_T(\theta^\sharp,\theta^\sharp)/f_\delta$ on $T$ (where $\mathrm{II}_T(v,w)=g(\nabla_v\nu,w)$ and $X(\theta(\nu))=0$). Integrating and letting $\delta\downarrow0$ gives $\int_{\theta\ne0}|\nabla\theta|^2/|\theta|\le C M_\theta A$.

Pulling the boundary collar back to a lifted tangent disk times a half-interval where a local Neumann primitive of $\theta$ has oscillation $\le C M_\theta$, boundary Schauder estimates give $|\nabla_T\theta|\le C M_\theta$ on $T$, so $|\theta|\ge M_\theta/2$ everywhere on $T$ once $\operatorname{diam}_T(T)<\varepsilon_{\mathrm{diam}}$. Let $\eta$ be the intrinsic harmonic one-form on $T$ cohomologous to $\theta|_T$: at a critical point of their difference potential $\eta=\theta|_T$, so $\max_T|\eta|\ge M_\theta/2$, and interior elliptic gradient bounds on lifted disks give $\min_T|\eta|\ge\half\max_T|\eta|\ge M_\theta/4$ after shrinking $\varepsilon_{\mathrm{diam}}$ if needed. If a primitive closed curve $c\subset T$ vanishes in $H_1(P;\mathbb Z)$, then $[c]$ spans $\ker(H_1(T;\mathbb Z)\to H_1(P;\mathbb Z))$ and is therefore Poincar\'e dual on $T$ up to sign to the primitive restricted class $[\eta]$, so
\[
 \tfrac14 A(\max_T|\eta|)^2\le\int_T|\eta|^2=\left|\int_c *_T\eta\right|\le\operatorname{length}(c)\max_T|\eta|,
\]
whence $A\max_T|\eta|\le 4\operatorname{length}(c)$ and, by $\max_T|\eta|\ge M_\theta/2$,
\begin{equation}
 M_\theta A\le 8\operatorname{length}(c).
 \label{eq:V2}
\end{equation}
Integrating $\theta$ to a circle map $v:P\to\R/\mathbb Z$, $v|_T$ is a submersion with primitive periods, hence connected circle fibers (a disconnected fiber would give $\pi_1$-image of index $>1$). Every regular level $\Sigma_t\subset P$ is therefore a compact orientable surface with a single boundary circle (so $\chi(\Sigma_t)=1-2g_{\mathrm{main}}+\sum_{\text{closed}}(2-2g_a)$ is odd, $|\chi(\Sigma_t)|\ge1$) meeting $T$ orthogonally, with $|\mathrm{II}_{\Sigma_t}|\le|\nabla\theta|/|\theta|$ and boundary geodesic curvature bounded by $|\mathrm{II}_T|$. Integrating Gauss--Bonnet over $t\in\R/\mathbb Z$ via the Gauss equation, coarea, \eqref{eq:V1} and~\eqref{eq:V2} yields
\[
 2\pi\le C\left(M_\theta\int_P r^{-2}+\int_{\theta\ne0}\frac{|\nabla\theta|^2}{|\theta|}+M_\theta A\right)\le C'\operatorname{length}(c),
\]
proving $\operatorname{length}(c)\ge 2\pi/C'=\ell_*$ whenever $[c]=0\in H_1(P;\mathbb Z)$.

\emph{Step 3: Survival of a short loop in every piece via bounded circle maps.}
Let $U$ be a piece with boundary tori $T_1,\ldots,T_b$ ($b\ge1$), measured in its rescaled piece metric $g_{\mathrm{orig}}$: $\operatorname{Vol}(U)\to0$, $|T_i|\to0$, $\operatorname{diam}(U)\le D_0$, and collar and curvature-derivative bounds are uniform. Interpolating smoothly in collar flow coordinates to exact product metrics $\dd t^2+g_{T_i}$ near each $T_i$ produces a metric $g'$ on $U$ that is uniformly $\Lambda$-bilipschitz to $g_{\mathrm{orig}}$ with uniform curvature-derivative bounds; doubling $(U,g')$ across $\rd U$ yields a closed, connected, oriented Riemannian three-manifold $(D,g')$ of bounded diameter whose length-nonincreasing fold $\pi:D\to U$ gives $d_D(x,y)=d_{(U,g')}(x,y)$ for all $x,y\in U$. Note that Step~2 always uses $g_{\mathrm{orig}}$, while short loops in $g'$ and $g_{\mathrm{orig}}$ differ in length by a factor at most $\Lambda$.

We claim that on pieces at scale $k\to\infty$ there exist closed loops in $U$ of $g'$-length tending uniformly to zero whose classes in $H_1(U;\mathbb Q)$ are nonzero. Suppose to the contrary that along a sequence of pieces every loop in $U$ of $g'$-length $<c$ ($c>0$ fixed) dies in $H_1(U;\mathbb Q)$. In $S^3$, if a connected component $Y$ of $S^3\setminus\operatorname{int}U$ met two distinct boundary tori $T_i\ne T_j$, concatenating a path in $U$ from $T_i$ to $T_j$ with a path in $Y$ back to $T_i$ would produce a loop in $S^3$ meeting $T_i$ once transversely, contradicting separation in $S^3$; thus $S^3\setminus\operatorname{int}U$ consists of $b$ pairwise disjoint compact sides $X_1,\ldots,X_b$ with $\rd X_i=T_i$ and $H_1(X_i;\mathbb Z)\cong\mathbb Z$ (whether the tori are nested or knotted). Mayer--Vietoris for $S^3=U\cup\bigsqcup_{i=1}^b X_i$ gives
\[
 \bigoplus_{i=1}^b H_1(T_i;\mathbb Z)\simeq H_1(U;\mathbb Z)\oplus\mathbb Z^b ,
\]
so $H_1(U;\mathbb Z)\cong\mathbb Z^b$ is torsion-free of rank $b$, generated by boundary inclusions, and every loop of $g'$-length $<c$ dies integrally in $H_1(U;\mathbb Z)$.

Fix $\delta<c/100$ small compared with the collar widths and normal-lift radii. Choose a maximal $\delta$-separated net $x_1,\ldots,x_N\in U$ in $g'$; by Bishop--Gromov relative volume comparison on $(D,g')$ (which has $\Ric_{g'}\ge -2K$ and bounded diameter), $N\le N_{\max}$ is uniformly bounded. For each unordered pair $\{i,j\}$ with $d_{(U,g')}(x_i,x_j)<5\delta$, fix one shortest path $e_{ij}=e_{ji}^{-1}$ in $(U,g')$ via folding from $D$. Given any class in $H^1(U;\mathbb Z/2)$, lift it to an integral class in $H^1(U;\mathbb Z)$ and evaluate on each oriented edge $e_{ij}$ closed up by fixed base paths to obtain antisymmetric integers $\tilde c_{ij}=-\tilde c_{ji}$ satisfying $\tilde c_{ij}+\tilde c_{jk}+\tilde c_{ki}=0$ on every $3$-clique (whose perimeter is $<15\delta<c$). Because $N\le N_{\max}$, there are only finitely many labeled graphs on $\le N_{\max}$ vertices and finitely many mod-$2$ residue patterns; fixing one integer solution $(c_{ij})$ of the antisymmetry and $3$-clique equations for each realized pair bounds $\max|c_{ij}|\le C_*$ uniformly while preserving $c_{ij}\equiv\tilde c_{ij}\pmod2$.

Smooth $d_D(x_j,\cdot)$ via normal lifts on $(D,g')$ to error $<0.05\delta$ with uniformly bounded derivatives of all orders, take cutoffs positive where the smoothed distance is $<1.9\delta$ (hence on $B_{(U,g')}(x_j,1.8\delta)$) and supported in $B_{(U,g')}(x_j,2\delta)$, and divide by their sum to form a smooth partition of unity $\{\psi_j\}$ on $U$ with uniformly bounded derivatives of all orders. On $V_i=\{\psi_i>0\}$, set
\[
 f(x)=\sum_j \psi_j(x)c_{ij}\pmod1\qquad(c_{ii}=0).
\]
Whenever $\psi_i(x),\psi_k(x),\psi_j(x)>0$, pairwise distances among $x_i,x_j,x_k$ are $<4\delta<5\delta$, so $\{i,j,k\}$ is a $3$-clique and $\sum_j\psi_j(x)(c_{ij}-c_{kj})=c_{ik}\in\mathbb Z$ on $V_i\cap V_k$, making $f:U\to\R/\mathbb Z$ smooth with uniformly bounded derivatives of all orders. Represent each integral homology class in degree one by a piecewise smooth closed loop in $U$. Subdividing this loop into arcs of $g'$-length $<\delta/2$ (each starting within $\delta$ of some center $x_i$, hence staying inside $B_{(U,g')}(x_i,1.5\delta)\subset V_i$) and joining endpoints to assigned centers by paths of length $<2\delta$ shows that $f$ has the prescribed mod-$2$ period up to loops of length $<5\delta$ and $<9\delta$, which vanish in $H_1(U;\mathbb Z)$.

On each $T_m$, any two such maps $f_1,f_2$ satisfy $|\int_{T_m}\dd f_1\wedge\dd f_2|\le C|T_m|\to0$, so the integer $\int_{T_m}\dd f_1\wedge\dd f_2$ vanishes. Reducing modulo $2$, the restriction image of $H^1(U;\mathbb Z/2)$ in $H^1(T_m;\mathbb Z/2)\cong(\mathbb Z/2)^2$ is isotropic for the nondegenerate mod-$2$ cup product, hence of dimension $\le1$; dualizing, each $\operatorname{im}(H_1(T_m;\mathbb Z/2)\to H_1(U;\mathbb Z/2))$ has dimension $\le1$, and since the $b$ images span $H_1(U;\mathbb Z/2)\cong(\mathbb Z/2)^b$, each has dimension $1$ and they form a direct sum. Choose a bounded circle map $f$ whose mod-$2$ class restricts nontrivially on $T_1$ and trivially on $T_2,\ldots,T_b$.

Applying Sard's theorem on subsequential limits of finitely many interior normal lifts and collar product half-charts (including the boundary restrictions $f|_{T_m}$, whose critical values have measure zero even if some $f|_{T_m}$ is constant) produces a band $I\subset\R/\mathbb Z$ of fixed width on which $|\nabla f|\ge c_1>0$ in $U$ and $|\nabla_{T_m}(f|_{T_m})|\ge c_1>0$ on $(f|_{T_m})^{-1}(I)$. By coarea and Chebyshev's inequality on $I$, there is a regular level $\Sigma_t=f^{-1}(t)$ ($t\in I$) with $\operatorname{Area}(\Sigma_t)\to0$ and $\operatorname{Length}(\rd\Sigma_t)\to0$. Orthogonality at $\rd U$ is not needed: $|\mathrm{II}_{\Sigma_t}|\le|\nabla^2 f|/|\nabla f|\le C$, while each curve $\gamma\subset\rd\Sigma_t\cap T_m$ has curvature in $T_m$ bounded by $|\nabla_{T_m}^2 f|/|\nabla_{T_m}f|\le C$ and ambient curvature in $U$ bounded by that plus $|\mathrm{II}_{T_m}|\le C$, which bounds its geodesic curvature inside $\Sigma_t$ as well. No component circle of $\rd\Sigma_t\cap T_m$ can bound a disk in $T_m$ (Gauss--Bonnet on that disk would give $2\pi\le C(|T_m|+\operatorname{Length})\to0$), so on each $T_m$ the boundary circles of $\Sigma_t$ are disjoint essential simple closed curves, hence primitive and parallel, with mod-$2$ count equal to the mod-$2$ class of $f|_{T_m}$: odd on $T_1$ and even on $T_2,\ldots,T_b$. Thus the co-oriented (hence orientable) compact surface $\Sigma_t$ has an odd total number $B_{\mathrm{tot}}$ of boundary circles, giving $\chi(\Sigma_t)=\sum_{\mathrm{comp}}(2-2g_{\mathrm c}-b_{\mathrm c})\equiv B_{\mathrm{tot}}\equiv1\pmod2$, so $|\chi(\Sigma_t)|\ge1$ while Gauss--Bonnet gives $2\pi|\chi(\Sigma_t)|\le C(\operatorname{Area}(\Sigma_t)+\operatorname{Length}(\rd\Sigma_t))\to0$, a contradiction.

\emph{Step 4: Parallel-transport loop carrying and Lagrangian rejoining.}
Let $\gamma_0\subset U$ be the short loop from Step~3 of $g'$-length $\ell\to0$ based at $p_0\in U$, with class $h=[\gamma_0]\ne0\in H_1(U;\mathbb Q)$. On the oriented double $(D,g')$, parallel transport around $\gamma_0$ is a rotation $R_0\in SO(3)$ through some angle $\vartheta_0$ about an axis; by Dirichlet's pigeonhole principle on $\vartheta_0/(2\pi)$, some iterate $1\le k\le K_\ell=\lceil\ell^{-1/2}\rceil$ (depending only on $\gamma_0$) satisfies $\|R_0^k-I\|_{\mathrm{op}}\le 2\pi/(K_\ell+1)\le 2\pi\sqrt\ell$, while $k\gamma_0$ has length $k\ell=O(\sqrt\ell)$. For any point $q$ on any boundary torus $T_i$, choose a minimizing geodesic $t\mapsto\exp_{p_0}(t v_0)$ ($t\in[0,1]$, $|v_0|\le\operatorname{diam}(D)$) in $(D,g')$ from $p_0$ to $q$, parallel-transport $v_0$ along $k\gamma_0$ to $R_0^k v_0\in T_{p_0}D$, close back to $v_0$ in $T_{p_0}D$ along the straight chord $W(u)=(1-u)R_0^k v_0+u v_0$ ($u\in[0,1]$, $|W(u)|\le|v_0|$, $|v_0-R_0^k v_0|=O(\sqrt\ell)$), and define the cylinder $H(t,\tau)=\exp_{\beta(\tau)}(t\Gamma(\tau))$ ($t\in[0,1]$) around the closed path $(\beta(\tau),\Gamma(\tau))$. By the standard Gronwall bound on $|J|^2+|D_t J|^2$ for the Jacobi equation along $t\in[0,1]$ under $|\Rm_{g'}|\le K$ (which requires no conjugate-point restriction), $H(1,\cdot)$ is a closed loop in $D$ through $q$ of length $O(\sqrt\ell)$. Folding via $\pi:D\to U$ fixes $\pi(H(0,\cdot))=k\gamma_0\subset U$ and yields a loop in $U$ through $q$ of length $O(\sqrt\ell)$ freely homotopic in $U$ to $k\gamma_0$ (hence of class $kh\ne0\in H_1(U;\mathbb Q)$); for small $\ell$ it stays inside the fixed-width product collar of $T_i$ and projects to a loop $c_q\subset T_i$ through $q$ of length $O(\sqrt\ell)$ with $\iota_{i*}[c_q]=kh\ne0$.

Perturbing $c_q$ slightly on $T_i$ to a generic smooth immersion and resolving transverse crossings by oriented smoothing changes the cycle only inside small disks without increasing length beyond $O(\sqrt\ell)$, decomposing it into disjoint oriented simple closed curves on $T_i$ of total class $[c_q]\ne0$; at least one component is essential on $T_i$, hence represents a primitive integral class $\pm e_i\in H_1(T_i;\mathbb Z)$ of length $O(\sqrt\ell)$ with $\mathbb Q e_i$ mapping onto $\mathbb Q h$. Moreover, if $\operatorname{diam}_{T_i}(T_i)\ge\varepsilon_0/10>0$ in a piece's units, any two nonzero classes on $T_i$ represented by loops of length $o(1)$ must be proportional: if independent classes $\alpha,\beta$ had short representatives $c_\alpha,c_\beta$, then $c_\alpha\cap c_\beta\ne\emptyset$ and for every $x\in T_i$ the short curve $c_x$ (having $[c_x]\ne0$) has nonzero intersection number with $\alpha$ or $\beta$, hence meets $c_\alpha\cup c_\beta$, forcing $\operatorname{diam}_{T_i}(T_i)\le\sup_x\operatorname{length}(c_x)+\operatorname{length}(c_\alpha)+\operatorname{length}(c_\beta)=o(1)<\varepsilon_0/10$. Because adjacent piece units differ only by the factor $10$, a torus of diameter $\ge\varepsilon_0$ in one piece's units has diameter $\ge\varepsilon_0/10$ in the neighbor's, so both pieces share the same short rational line $\mathbb Q e_i$.

In $H_1(\cdot;\mathbb Q)$, choose $h_i\in\mathbb Q e_i$ on each $T_i$ with $\iota_{i*}(h_i)=h$, and choose $q_i\in H_1(T_i;\mathbb Q)$ with intersection number $[h_i,q_i]_{\rd U}=1$ in the induced boundary orientation of $\rd U$. Because $\bigoplus_i H_1(T_i;\mathbb Q)\to H_1(U;\mathbb Q)$ is surjective onto a $b$-dimensional space, $H^1(U;\mathbb Q)\to\bigoplus_i H^1(T_i;\mathbb Q)$ is injective; its $b$-dimensional image is isotropic by Stokes' theorem and annihilates $K_U=\ker(\bigoplus_i H_1(T_i;\mathbb Q)\to H_1(U;\mathbb Q))$ under boundary duality, so $K_U$ has dimension $b$ and is Lagrangian. Since $h_1-h_j\in K_U$ ($2\le j\le b$), any $w=\sum_{i=1}^b(a_i h_i+b_i q_i)\in K_U$ satisfies $0=[h_1-h_j,w]_{\rd U}=b_1-b_j$, so $b_1=\cdots=b_b=\beta$. Elements of $K_U$ with $\beta=0$ satisfy $(\sum_i a_i)h=0$ with $h\ne0$, forming a $(b-1)$-dimensional subspace; hence $K_U$ contains an element with $\beta=1$, yielding in $H_1(U;\mathbb Q)$ the relation
\begin{equation}
 \sum_{i=1}^b\iota_{i*}(q_i)=Ch
 \label{eq:lagrel}
\end{equation}
for every $b\ge1$, without classifying $U$ as a Seifert fiber space.

Attaching a compact side $P$ (an outward finite branch) along $T_j$ quotients by $\ker(H_1(T_j;\mathbb Q)\to H_1(P;\mathbb Q))$ by Mayer--Vietoris and surjectivity of $H_1(T_j)\to H_1(P)$; when $h_j$ survives in $P$, this kernel is one-dimensional and substitutes $q_j=c_j h$. Take $\varepsilon_0=\varepsilon_{\mathrm{diam}}$ from Step~2 and choose $k_0$ so large that for all pieces at scale $k\ge k_0$, the primitive short representatives $\pm e_i$ have $g_{\mathrm{orig}}$-length below $\ell_*$ in cut units. Then no outward short line $\mathbb Q e_j$ of a piece at scale $\ge k_0$ can die in its compact side $P$: otherwise choose a deepest (extremal) such edge in its finite branch; its primitive integral generator $e_j$ dies in $H_1(P;\mathbb Z)\cong\mathbb Z$ by torsion-freeness, so Step~2 forces $\operatorname{diam}_{T_j}(T_j)\ge\varepsilon_{\mathrm{diam}}$, whence the adjacent outward piece $U'$ shares the same short line $\mathbb Q e_j=\mathbb Q h'_{\mathrm{in}}$ on $T_j$ while all further outward compact sides of $U'$ preserve $h'$ and substitute $q'_m=c'_m h'$, leaving only~\eqref{eq:lagrel} in the form $q'_{\mathrm{in}}=C'h'$ on $U'\cup(\text{outward branches}) = P$; hence $\ker(H_1(T_j;\mathbb Q)\to H_1(P;\mathbb Q))=\mathbb Q(q'_{\mathrm{in}}-C'h'_{\mathrm{in}})$ does not contain $h'_{\mathrm{in}}$ (if $h'$ lay in the span of the outward relations, $\sum_{m\,\text{out}}\alpha_m(q'_m-c'_m h'_m)-h'_{\mathrm{in}}\in K_{U'}$ would have zero $q'_{\mathrm{in}}$-coefficient, forcing $\alpha_m=0$ and $h'=0$), a contradiction.

Along the infinite trunk ($k\ge k_0$), every piece with all its finite compact branches attached is therefore a compact region $V_k\subset S^3$ bounded by two tori $T_{\mathrm{in}},T_{\mathrm{out}}$ whose two-dimensional boundary kernel $K_{V_k}$ is spanned by $h_{\mathrm{in}}-h_{\mathrm{out}}$ and $q_{\mathrm{in}}+q_{\mathrm{out}}-C''h_{\mathrm{in}}$. Any element of $K_{V_k}$ supported on a single boundary torus vanishes, so both $H_1(T_{\mathrm{in}};\mathbb Q)\to H_1(V_k;\mathbb Q)$ and $H_1(T_{\mathrm{out}};\mathbb Q)\to H_1(V_k;\mathbb Q)$ are injective. Iterated Mayer--Vietoris gluing along $k\ge k_0$ preserves injectivity into every finite union (without needing slope matching along the trunk), and since singular chains have compact support, $H_1(T_{\mathrm{in},k_0};\mathbb Q)\cong\mathbb Q^2$ injects into the full unbounded exterior of $T_{\mathrm{in},k_0}$ in $\R^3$. Yet in $S^3$ that exterior minus $\{\infty\}$ has the same first homology $\mathbb Q$ as the compact side in $S^3$ (removing an interior point in dimension three preserves $H_1$), a contradiction. Thus $v_\infty>0$.
\end{proof}

\begin{proposition}[Euclidean rescaled annuli and band coverage]\label{prop:annuli}
Assume~\eqref{eq:appdecay} and $v_\infty>0$, together with a smooth harmonic map $\Phi=(V,\omega):\R^3\setminus\overline B(o,r_0)\to\mathbb H^2$ satisfying~\eqref{eq:ernstric}--\eqref{eq:ernst}.
\begin{enumerate}
\item[\textup{(a)}] Fix $v>0$. Along any sequence $S\to\infty$ and points $p$ with $r(p)=S$ and $\operatorname{Vol}_g B(p,S/20)\ge vS^3$, there exist smooth embeddings $F_S:\{1/8\le|z|\le16\}\to\R^3$ containing $p$ such that $\|S^{-2}F_S^*g-I\|_{C^m}+\|r\circ F_S/S-|z|\|_{C^0}\to0$ for every integer $m\ge0$.
\item[\textup{(b)}] Choosing $0<v<\half\omega_3(1/20)^3$ (where $\omega_3=4\pi/3$), there exist a scale $S_0$ and points $p_j$ at $r(p_j)=S_j=2^j S_0$ ($j\ge0$) satisfying the volume test of~\textup{(a)} whose charts $z_j=F_{S_j}^{-1}$ satisfy $\|S_j^{-2}F_{S_j}^*g-I\|_{C^m}+\|r\circ F_{S_j}/S_j-|z|\|_{C^0}\to0$ for every $m\ge0$ and cover $\{1\le r/S_j\le 2.5\}$ for each large $j$, with both $z_j$ and $z_{j+1}$ defined across $\{1.5\le r/S_j\le 2.5\}$.
\end{enumerate}
\end{proposition}

\begin{proof}
For~(a), it suffices to extract a convergent subsequence from any sequence $(S,p)$. Cut at regular smoothed levels near $S/100$ and $100S$ as in Step~1 of Theorem~\ref{thm:cubic} (making no assumption on cut topology) and double the single piece containing $p$ across collar-product modifications outside $1/10<r/S<20$. The closed oriented doubles $(D_S,g_S)$ have $g_S\equiv S^{-2}g$ on $1/10<r/S<20$ in the original half, uniformly bounded diameter and curvature derivatives $|\nabla^j\Rm_{g_S}|\le C_j$, and total volume $\operatorname{Vol}_{g_S}(D_S)\ge\operatorname{Vol}_{g_S}B(p,1/20)\ge v>0$.

We first give an elementary uniform lower bound on the injectivity radius $\iota_S=\min_{x\in D_S}\operatorname{inj}_{g_S}(x)$. If $\iota_S\to0$ along a subsequence, then for $\iota_S<\pi/\sqrt K$ (below the conjugate radius), pick $x_*\in D_S$ attaining the global minimum $\operatorname{inj}_{g_S}(x_*)=\iota_S$ and a cut point $y_*\in D_S$ with $d_{g_S}(x_*,y_*)=\iota_S$. There are two distinct minimizing unit-speed segments from $x_*$ to $y_*$ of length $\iota_S$: their terminal tangent vectors at $y_*$ must be opposite (otherwise moving $y_*$ slightly opposite to their sum direction shortens both local exponential branches below $\iota_S$), and because $\iota_S\le\operatorname{inj}_{g_S}(y_*)\le d_{g_S}(y_*,x_*)=\iota_S$, reversing roles shows their initial vectors at $x_*$ are opposite as well, forming a smooth closed unit-speed geodesic $\sigma$ of length $2\iota_S$ through $x_*$. On $B_{T_{x_*}D_S}(0,2R_1)$ with $2R_1<\pi/\sqrt K$, $\exp_{x_*}$ is a local diffeomorphism with $\|(d\exp_{x_*})_w^{-1}\|\le C_1$ and $|\det d\exp_{x_*}|\le C_2$. The multiples $v_m=2m\iota_S\dot\sigma(0)$ with $|v_m|<R_1$ give $m_*\ge c_1/\iota_S$ preimages of $x_*$. Fixing $r_1=R_1/(2C_1)$ (independent of $\iota_S$), every $q\in B_{g_S}(x_*,r_1)$ is joined from $x_*$ by a minimizer of length $<r_1$, which lifts through the local diffeomorphism $\exp_{x_*}$ from each $v_m$ at Euclidean speed $\le C_1$ to $m_*$ endpoints $w_m(q)\in B_{T_{x_*}}(0,2R_1)$ that are pairwise distinct by uniqueness of path lifting through the local diffeomorphism $\exp_{x_*}$. Counting multiplicity in the area formula gives $m_*\operatorname{Vol}_{g_S}B_{g_S}(x_*,r_1)\le\int_{B(0,2R_1)}|\det d\exp_{x_*}|\le C_3$, so $\operatorname{Vol}_{g_S}B_{g_S}(x_*,r_1)\le C_4\iota_S\to0$, contradicting Bishop--Gromov relative volume comparison on $(D_S,g_S)$.

Fix $a>0$ with $8a<\inf_S\iota_S$ and pass to a subsequence so a maximal $a$-separated net $x_1,\ldots,x_{N_{\mathrm{net}}}\in D_S$ has fixed cardinality $N_{\mathrm{net}}$. With a smooth cutoff $\chi(t)$ equal to $1$ on $[0,2a]$ and $0$ on $[3a,\infty)$ and normal coordinates $e_\alpha=\exp_{x_\alpha}^{-1}$ on $B_{g_S}(x_\alpha,8a)$, embed $F_{\mathrm{emb}}:D_S\to\R^{4N_{\mathrm{net}}}$ by $\alpha\mapsto(\chi(|e_\alpha|),\chi(|e_\alpha|)e_\alpha)$. If $|e_\alpha(x)|\le a$ and $|F_{\mathrm{emb}}(y)-F_{\mathrm{emb}}(x)|<\tau=\min(1/5,a/5)$, then $\chi(|e_\alpha(y)|)>4/5>0$ (so $y\in B_{g_S}(x_\alpha,3a)$) and $|e_\alpha(y)|<(a+\tau)/(1-\tau)\le\frac32 a<2a$, where $\chi\equiv1$ and the $\alpha$-th vector block equals $e_\alpha(y)$. Extracting smooth limits of the chart embeddings and metrics on the closed $5a$-disks and a Hausdorff limit $D_\infty\subset\R^{4N_{\mathrm{net}}}$ therefore represents $D_\infty$ in every ambient $\tau$-ball as a single smooth $3$-dimensional graph without extra sheets; orthogonal projection onto $D_\infty$ gives diffeomorphisms $\Psi_S:D_S\to D_\infty$ for large $S$ under which $(\Psi_S)_*g_S\to g_\infty$ in $C^\infty$.

Reflect $s_S=r/S$ symmetrically across the seams of $D_S$: it is uniformly Lipschitz (from the uniform bilipschitz collar modification, and $1$-Lipschitz on the untouched half $1/10<r/S<20$) and converges uniformly to $s$ on $D_\infty$. On the rescaled manifold $(\R^3,S^{-2}g)$ prior to doubling, outside $B(o,\epsilon_S)$ ($\epsilon_S=r_0/S$), Laplacian comparison gives the nonnegative Radon measure $\nu_S=2(s_S-\epsilon_S)^{-1}\dd V_S-\Delta s_S\ge0$. For any $\phi\in C_c^\infty((1/10,20))$, weak integration by parts with $|\dd s_S|=1$ a.e.\ and convergence of the radial volume distribution to $v_\infty t^3$ from Step~1 of Theorem~\ref{thm:cubic} give
\[
 \int\phi(s_S)\,\dd\nu_S
 =\int\left(\frac{2\phi(s_S)}{s_S-\epsilon_S}+\phi'(s_S)\right)\dd V_S
 \longrightarrow 3v_\infty\int_{1/10}^{20}\big(t^2\phi(t)\big)'\,\dd t=0 .
\]
Because $\nu_S\ge0$, its mass on any compact subband of $\{1/10<s<20\}$ in $D_S$ (at most twice the untouched original half) tends to zero. Passing both $\Delta s_S$ and the semiconcave Radon-measure product rule $\Delta(s_S^2)=2s_S\Delta s_S+2\,\dd V_S$ to $\mathcal D'(\{1/10<s<20\})$ on $D_\infty$ yields $\Delta_{g_\infty}s=2/s$ (whence $s$ is $C^\infty$ by elliptic regularity since $s>0$) and $\Delta_{g_\infty}(s^2)=6$, whence $|\dd s|_{g_\infty}=1$.

On the connected component of $\{1/10<s<20\}\subset D_\infty$ containing $p_\infty$ (whose compact subbands have compact closure in $D_\infty$ and therefore lie entirely in the untouched original half for large $S$), Bochner's formula for $s$ gives $|\nabla^2 s|^2+\Ric_{g_\infty}(\nabla s,\nabla s)=-\nabla s\cdot\nabla(2/s)=2/s^2$; since $\nabla^2 s(\nabla s,\cdot)=0$, $\tr\nabla^2 s=2/s$ and $\Ric_{g_\infty}\ge0$, Cauchy--Schwarz forces the two transverse eigenvalues of $\nabla^2 s$ to equal $1/s$ and $\Ric_{g_\infty}(\nabla s,\nabla s)=0$, making the band a metric cone $\dd s^2+s^2 h_\infty$ over a closed connected oriented surface $L_\infty$. Normalizing $\Phi(p)$ to a fixed basepoint by a hyperbolic isometry, $\Phi$ converges in $C^\infty$ to a harmonic map $\Phi_\infty$ on the band with $\Phi_\infty^*h_{\mathrm H}=\Ric_{g_\infty}$; radial Ricci flatness makes $\Phi_\infty$ constant in $s$, and integrating $\Delta_{L_\infty} d_{\mathrm H}^2(\Phi_\infty,q_0)\ge 2|\dd\Phi_\infty|^2$ over the closed link $L_\infty$ forces $\Phi_\infty$ to be constant, so the cone is Ricci-flat (hence flat in dimension three) and $(L_\infty,h_\infty)$ is an oriented closed surface of Gauss curvature $1$, hence the unit round $\sph$. Pulling back the Euclidean cone coordinates $z\in\{1/8\le|z|\le16\}$ proves~(a).

For~(b), covering $\{S<r<2S\}$ by $N_0$ balls of radius $S/40$ (each contained in the $S/20$-ball around any of its points) and using $v_\infty>0$ supplies at every large $S$ a point $p\in\{S<r<2S\}$ with $\operatorname{Vol}_g B(p,S/20)\ge v' S^3$ for a positive constant $v'=c_0 v_\infty>0$, hence with $S'=r(p)\in(S,2S)$ satisfying $\operatorname{Vol}_g B(p,S'/20)\ge (v'/8)(S')^3$; applying~(a) with threshold $\min(v,v'/8)>0$ shows that for large $S_0=S'$ this starting point $p_0=p$ ($r(p_0)=S_0$) already has $B(p_0,S_0/20)$ Euclidean up to $o(1)$, hence satisfies the $v$-test $\operatorname{Vol}_g B(p_0,S_0/20)>v S_0^3$. Moreover, by sequential contradiction from~(a), for each integer $k\ge1$ there exists $R_k\uparrow\infty$ such that every point at radius $S\ge R_k$ meeting the $v$-test admits an embedding $F_S$ with $\|S^{-2}F_S^*g-I\|_{C^k}+\|r\circ F_S/S-|z|\|_{C^0}\le 1/k$; choosing $k=k(S)=\max\{k:S\ge R_k\}\to\infty$ yields embeddings $F_S$ converging uniformly in $C^m$ for every fixed $m\ge0$ as $S\to\infty$. Given $p_j$ at $r(p_j)=S_j=2^j S_0$ with chart $W_j=\{1/8\le|z_j|\le16\}$, continuity of $r/S_j=|z_j|+o(1)$ along a radial segment $[1.9,2.1]$ in $W_j$ selects $p_{j+1}\in W_j$ with $r(p_{j+1})=2S_j=S_{j+1}$, whose $S_{j+1}/20$-ball is Euclidean up to $o(1)$ and therefore has volume $(1+o(1))\omega_3(S_{j+1}/20)^3>v S_{j+1}^3$, propagating the ball test inductively for all $j\ge0$.

Note that by invariance of domain, the topological frontier of any compact closed-annulus chart image is the image of its two boundary spheres, so a connected path starting inside the chart whose $r$-values avoid those of the two boundary spheres cannot leave the chart. Set $A_j=\{1/4<|z_j|<4\}\subset W_j$. Joining any point of $\{|z_j|=4\}$ radially and angularly in $z_j$ to $p_{j+1}\in A_{j+1}$ keeps $r/S_j\in[1.8,4.2]$, hence $r/S_{j+1}\in[0.9,2.1]$ strictly away from $1/4+o(1)$ and $4+o(1)$, so $\{|z_j|=4\}\subset A_{j+1}$; similarly, joining $\{|z_{j+1}|=1/4\}$ in $z_{j+1}$ to $p_{j+1}\in A_j$ keeps $r/S_{j+1}\in[0.24,1.1]$, hence $r/S_j\in[0.48,2.2]$, so $\{|z_{j+1}|=1/4\}\subset A_j$. Thus $\bigcup_{j\ge0}A_j$ is open, unbounded, and has compact frontier contained in the embedded sphere $\{|z_0|=1/4\}$, so its complement lies in the closure of the bounded component of $\R^3\setminus\{|z_0|=1/4\}$ and $\bigcup_{j\ge0}A_j$ contains $\{r\ge R_*\}$. Finally, any point $x$ with $1\le r(x)/S_j\le 2.5$ (for large $j$) lies in some $A_k$ with $j-2\le k\le j+3$; joining $x$ radially and angularly in $z_k$ to $p_k$ and then joining consecutive chosen points $p_m\leftrightarrow p_{m+1}$ in the earlier chart $z_m$ produces a connected path to $p_j\in\operatorname{int}W_j$ along which $r/S_j\in[0.24,8.1]\subset(1/8+o(1),16-o(1))$, keeping $x\in W_j$. When $1.5\le r(x)/S_j\le 2.5$, one has $j-1\le k\le j+3$, improving the path range to $r/S_j\in[0.49,8.1]$, i.e.\ $r/S_{j+1}\in[0.245,4.05]\subset(1/8+o(1),16-o(1))$; since $p_j$ connects to $p_{j+1}\in\operatorname{int}W_{j+1}$ along the same safe range, $x\in W_j\cap W_{j+1}$.
\end{proof}

\section{The analytic correspondence with null data}\label{app:null}

We now specialize Theorem~\ref{thm:moments} to centered positive-mass ends
\begin{equation}
 M_0=m>0,\qquad J_0=0,\qquad M_1=0 ,
 \label{eq:center}
\end{equation}
and establish the quantitative analytic bijection with Ace\~na's Friedrich-cylinder null data~\cite[(10)--(16)]{acena}. Ace\~na's canonical conformal factor is
\begin{equation}
 \Omega_*=\frac{\chi-1/2}{m^2},\qquad
 h_*=\Omega_*^2\gamma,\qquad
 \phi_*=\Omega_*^{-1/2}Z .
 \label{eq:canonical}
\end{equation}
In any analytic completion satisfying~\eqref{eq:center}, the ratio
\[
 \frac{\Omega_*}{\Omega}
 =\frac{2\phi\cdot\phi}{m^2(1+\sqrt{1+4\Omega\,\phi\cdot\phi})}
\]
is real-analytic near $i$ with value $1$ and differential $0$ at $i$ (since $\dd(\phi\cdot\phi)(i)=2mM_1=0$), so $(h_*,\Omega_*,\phi_*)$ defines the same marked moments by Lemma~\ref{lem:conformal}, and satisfies $\phi_*\cdot\phi_*=m^2+m^4\Omega_*$. Ace\~na's two symmetric trace-free null-data sequences are
\begin{equation}
 \psi_j=(\D_{h_*}^j\phi_{*,J})(i)\quad(j\ge1),\qquad
 \Psi_{j+2}=(\D_{h_*}^j S_{h_*})(i)\quad(j\ge0),
 \label{eq:nulldata}
\end{equation}
of ranks $j$ and $j+2$, respectively.

Let $V_k$ be the complexified space of rank-$k$ symmetric trace-free tensors on $E_0$, and let $\HH=\bigoplus_{k\ge0}^{\ell^1}V_k$ be the $\ell^1$ direct sum equipped with the symmetric trace-free product; because orthogonal projection is contractive in the Hermitian Hilbert--Schmidt norm ($|AB|\le|A||B|$), $\HH$ is a unital commutative Banach algebra with product constant $1$. For a symmetric trace-free tensor field $T$, define the formal $\HH$-valued jet series $[T]_g(w)=\sum_{j\ge0}(\D_g^j T)(i)w^j/j!$, which satisfies $[TU]_g=[T]_g[U]_g$ and $[\D_g T]_g=[T]_g'$. Set
\[
 M(w)=\sum_{n\ge0}M_n\frac{w^n}{n!},\quad
 J(w)=\sum_{n\ge0}J_n\frac{w^n}{n!},\quad
 \varphi(s)=\sum_{j\ge1}\psi_j\frac{s^j}{j!},\quad
 \RR(s)=\sum_{j\ge0}\Psi_{j+2}\frac{s^j}{j!}.
\]

\begin{proposition}\label{prop:null}
For each fixed $m>0$, under~\eqref{eq:center} the correspondence between $(M_n,J_n)$ and $(\psi_j,\Psi_{j+2})$ is given between $\HH[[w]]$ and $\HH[[s]]$ by
\begin{align}
 F(w)&=\frac{M(w)^2+J(w)^2}{m^2},&
 s(w)&=\int_0^w F(t)^2\,\dd t ,
 \label{eq:F}\\
 \varphi(s(w))&=\frac{J(w)}{\sqrt{F(w)}},&
 \RR(s(w))&=\frac{2F'(w)^2-F(w)F''(w)}{F(w)^6}.
 \label{eq:nullmap}
\end{align}
For each fixed $m>0$, formulas~\eqref{eq:F}--\eqref{eq:nullmap} define a bijection between real symmetric trace-free moment sequences satisfying~\eqref{eq:bound} and~\eqref{eq:center} and real symmetric trace-free null-data sequences of ranks $j$ ($\psi_0=0$) and $j+2$ satisfying, for some $C',L'>0$,
\begin{equation}
 |\psi_j|+|\Psi_{j+2}|\le C'(L')^j j!\qquad(j\ge0).
 \label{eq:nullbound}
\end{equation}
\end{proposition}

\begin{proof}
In the radial gauge of Lemma~\ref{lem:radius} ($v=0$), put $q_*=\Omega_*/r^2$. Lemma~\ref{lem:highest} gives $[U]_g=(M,J)$ and $[S_g]_g=0$, while $[r^2]_g=0$ by radial Taylor expansion, so $[q_*]_g=F$. Applying~\eqref{eq:conformal} with $\kappa=\log q_*$ ($h_*=q_*^2 g$) shows by induction on derivatives in $s$ ($\dd s/\dd w=F^2$, $F(0)=1$) that for every rank-$k$ covariant symmetric trace-free field $T$,
\[
 [T]_{h_*}(s(w))=F(w)^{-2k}[T]_g(w).
\]
Applying this reparametrization to $\phi_{*,J}=q_*^{-1/2}U_J$ ($k=0$) and to $S_{h_*}$ ($k=2$, using $[S_{h_*}]_g=-(\log F)''+((\log F)')^2$ from~\eqref{eq:conformal}) yields~\eqref{eq:nullmap}.

Conversely, setting $A(s)=F(w(s))$ and denoting $\dd/\dd s$ by primes,~\eqref{eq:F}--\eqref{eq:nullmap} invert uniquely via the initial-value system
\begin{equation}
 A''=-\RR A,\quad A(0)=1,\quad A'(0)=0,\qquad
 w'=A^{-2},\quad w(0)=0,
 \label{eq:reverse}
\end{equation}
followed by
\begin{equation}
 (M,J)(w(s))=\sqrt{A(s)}\left(\sqrt{m^2-\varphi(s)^2},\;\varphi(s)\right),
 \label{eq:reversepair}
\end{equation}
taking the positive branch at $s=0$ (which recovers $M(0)=m>0$, $M_1=0$ from $A'(0)=0$, and $F(w(s))=A(s)$).

For convergence in mass units $m=1$ (where $|M_0|=1$ automatically gives $C\ge1$ in~\eqref{eq:bound}; general $m>0$ reduces to $m=1$ by rescaling $M/m,J/m$), on the $\HH$-ball $\|w\|_\HH\le b=(16CL)^{-1}$ geometric majorants give $\|M-1\|+\|J\|\le 1/15$, $\|F-1\|\le 31/225$, $\|F^2-1\|<1/3$, $\|F'\|\le 3CL$, $\|F''\|\le 8C^2L^2$ and $\|F^{-1}\|\le 225/194$. For $|s|\le b/2$, $w\mapsto s\,1_\HH+w-\int_0^w F^2$ contracts $\|w\|_\HH\le b$ into itself, giving a holomorphic inverse $w(s)$ along which $\|\varphi(s)\|<1$ and $\|\RR(s)\|\le 100C^2L^2$, so Cauchy estimates yield $|\psi_j|+|\Psi_{j+2}|\le(1+100C^2L^2)(32CL)^j j!$. Conversely, under~\eqref{eq:nullbound} the twice-integrated linear equation $A(s)=1-\int_0^s(s-u)\RR(u)A(u)\,\dd u$ contracts on a small disc in $\HH$, making $A(s)$, $w(s)=\int_0^s A(u)^{-2}\,\dd u$ (whose Fr\'echet derivative at $0$ is $\mathrm{id}_\HH$) and~\eqref{eq:reversepair} holomorphic near $0\in\HH$, whence Cauchy estimates recover~\eqref{eq:bound}. Finally, under the isometric grading automorphisms $\sigma_\lambda(T_k)=\lambda^k T_k$ ($|\lambda|=1$) of $\HH$, a holomorphic series $G(W)=\sum_{n\ge0}G_n W^n/n!$ near $0\in\HH$ has $G_n\in V_{n+r}$ for every $n$ if and only if $\sigma_\lambda(G(W))=\lambda^r G(\lambda\sigma_\lambda(W))$ for all $|\lambda|=1$ (evaluated at scalar $W=t\,1_\HH$). When $M_n,J_n\in V_n$ ($r=0$), one gets $r=0$ for $F$, hence $s(\lambda\sigma_\lambda(W))=\lambda\sigma_\lambda(s(W))$ and $w(\lambda\sigma_\lambda(S))=\lambda\sigma_\lambda(w(S))$, giving $r=0$ for $A$ and $\varphi$ ($\psi_j\in V_j$) and $r=2$ for $\RR=-A''/A$ ($\Psi_{j+2}\in V_{j+2}$); conversely, $\psi_j\in V_j$ and $\Psi_{j+2}\in V_{j+2}$ give $\sigma_\lambda(A(S))=A(\lambda\sigma_\lambda(S))$ by uniqueness in~\eqref{eq:reverse}, hence $w(\lambda\sigma_\lambda(S))=\lambda\sigma_\lambda(w(S))$ and $M_n,J_n\in V_n$, while all operations preserve real tensors.
\end{proof}

In units $m=1$, expanding~\eqref{eq:F}--\eqref{eq:nullmap} to low orders gives
\[
 \psi_1=J_1,\qquad \psi_2=J_2,\qquad
 \Psi_2=-2(M_2+J_1^2),\qquad
 \Psi_3=-2(M_3+3J_1J_2),
\]
matching~\cite[(42)--(44)]{acena} (our reflected mass potential puts $M_0=1$ on its positive branch $\phi_M>0$, so $(\nu^M_n,\nu^S_n)=(M_n,J_n)$).

\paragraph{Kerr at every rank.}
For Kerr with $m=1$ and rotation parameter $a$, write Boyer--Lindquist radius as $r_{\mathrm{BL}}=1+\rho^{-1}+\kappa_a\rho$ with $\kappa_a=(1-a^2)/4$~\cite[(3.7)--(3.10)]{hansen}. With right-handed $\dd r_{\mathrm{BL}}\wedge\dd\theta\wedge\dd\varphi$, substituting $\alpha_\varphi=2ar_{\mathrm{BL}}\sin^2\theta/(r_{\mathrm{BL}}^2-2r_{\mathrm{BL}}+a^2\cos^2\theta)$ into~\eqref{eq:spacetime} gives $\omega=2a\cos\theta/(r_{\mathrm{BL}}^2+a^2\cos^2\theta)$. Setting $x=\rho\sin\theta$, $z=\rho\cos\theta$, $B_a=1-\kappa_a\rho^2$ and $D_a=B_a^2-a^2 x^2$ in~\eqref{eq:potentials} and~\eqref{eq:canonical} gives
\[
 \Omega_*=\frac{\rho^2}{D_a},\qquad
 h_*=\frac{\dd x^2+\dd z^2}{D_a}+\frac{x^2 B_a^2}{D_a^2}\dd\varphi^2,\qquad
 \phi_*=\frac{(1+\kappa_a\rho^2,\,az)}{\sqrt{D_a}},
\]
whose apparent axis singularity cancels via $B_a^2-D_a=a^2 x^2$. Along the complexified null geodesic $x=\mathrm i u$, $z=u$ in the meridian $\varphi=0$ ($\rho^2=0$, $B_a=1$, $D_a=1+a^2 u^2$), the $h_*$-affine parameter satisfies $\dd s/\dd u=1/D_a$, so $s=\arctan(au)/a$, $\phi_*=(\cos(as),\sin(as))$ and $f_{\mathrm c}=xB_a/D_a=\mathrm i\sin(2as)/(2a)$, giving $\Ric_{h_*}(\rd_s,\rd_s)=-f_{\mathrm c}''/f_{\mathrm c}=4a^2$. Contracting the rank-$k$ homogeneous component of each graded series with $\nu^{\otimes k}$ for the null covector/vector $\nu=(\mathrm i,0,1)$ defines a coefficientwise algebra homomorphism on graded formal series sending $\D_{h_*}$ along the ray to $\dd/\dd s$; under this homomorphism,~\eqref{eq:reverse}--\eqref{eq:reversepair} give $A(s)=\cos(2as)$, $w(s)=\tan(2as)/(2a)$ (understood by continuity at $a=0$ as $s=u$, $f_{\mathrm c}=\mathrm i s$, and $w(s)=s$) and
\[
 M(w)+\mathrm i J(w)=\sqrt{\cos(2as)}\,e^{\mathrm i as}=(1-2\mathrm i aw)^{-1/2}
 =\sum_{n\ge0}\frac{(2n-1)!!}{n!}(\mathrm i a)^n w^n .
\]
Because axisymmetry restricts rank-$n$ trace-free tensors to multiples of $\STF((\dd z)^{\otimes n})$ and $\STF((\dd z)^{\otimes n})(\nu,\ldots,\nu)=1$, one obtains $M_n+\mathrm i J_n=(2n-1)!!(\mathrm i a)^n\STF((\dd z)^{\otimes n})$ for all $n\ge0$. In particular $\Psi_2=-2(M_2+J_1^2)=4a^2\STF((\dd z)^{\otimes2})$, whose contraction along $\nu$ recovers $\Ric_{h_*}(\rd_s,\rd_s)(0)=4a^2$. Since $\STF((\dd z)^{\otimes n})$ evaluates on the unit axis to $n!/(2n-1)!!$, dividing the axial component by $n!$ gives $(\mathrm i a)^n$, in agreement with~\cite[(3.14)]{hansen} after the mass reflection.

\subsection*{Provenance and verification}
This paper grew out of the author's as-yet unpublished philosophical work on elementary questions in the foundations of physics, such as what makes a collection of matter a single body, how mass and force are defined and calibrated, and what belongs to a physical system rather than to our representation of it. The author provided that corpus to large language models (GPT-6.3 Astra, Gemini~4 Carbon and Claude Opus~5.5) to explore its consequences in general relativity. Examining how a gravitating body's surrounding field relates to its internal stress and inertia led the models to ask which stationary vacuum exteriors can belong to a body at all, and first to classify the vacuum ends themselves before any material source is specified. From there, the models formulated the theorems on physical completeness and prescribed Geroch--Hansen multipole moments, developed the proofs, and produced the standalone Python verification scripts and the Lean~4 formalization. The preprint is archived together with its supplementary Lean~4 formalization and Python verification suite so that every step can be checked independently.

The Lean~4 (v4.36.0)/Mathlib companion uses only \texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound} (18{,}888 declarations guarded at build time via \texttt{\#guard\_msgs in \#print axioms} across \texttt{StationaryEnds/AxiomAudit1}--\texttt{12.lean} and \texttt{Solution.lean}, registered on the Palomar Registry as \href{https://palomar-registry.org/entry.html?id=PALOMAR-2026-12-20-000159&version=1}{\texttt{PALOMAR-2026-12-20-000159}}). The seven statements in \texttt{Challenge.lean} serve as independent comparison targets for the proofs in \texttt{Solution.lean}, checked across six independent Lean kernels. The companion proves Theorems~\ref{thm:moments}--\ref{thm:completeness} and Corollary~\ref{cor:full} in coordinates. It recovers the covariant moments of the analytic completion, proves the factorial bounds and realization theorem, and classifies the marked and centered spacetime germs. It also computes the ADM energy and momentum of a constant-time slice. The completion proof includes the Dirichlet boundary trace and uniqueness at finite H\"older regularity. The completeness equivalences use product charts. On a ball exterior the classification starts from completeness toward infinity, with no prescribed filling or preliminary decay assumption. The proof of Appendix~\ref{app:cubic} gives strict positivity of the limiting volume ratio. For the stationary equations the ratio tends to $4\pi/3$ uniformly in the center. The four standalone Python scripts in \texttt{verifiers/} perform exact symbolic checks and high-precision numerical stress tests with negative controls under \texttt{python -O}, including exact rational three-dimensional fixed-point solves through degree four for non-axisymmetric zero-mass and positive-mass moment data and discrete three-manifold cocycle/circle-map and annular coverage tests.
Authorship commitment (SHA-256): {\small\texttt{6ec8b329874dc85abb0283cbde94c488f517074a7bfd8e0bda9e6037600da61f}}.

\end{document}